\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor,needspace}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Ordinary-energy costs of vacuum entanglement embezzlement},pdfauthor={Mark Gladden},pdfsubject={C125 / DOTG16a}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Dom}{Dom}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\sech}{sech}

\DeclareMathOperator{\Rea}{Re}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\calA}{\mathcal A}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\braket}[2]{\langle#1\mid#2\rangle}
\newcommand{\qform}[2]{q_{#1}(#2)}
\newcommand{\pd}{\mathrm P}

\newcommand{\HS}{\mathrm{HS}}

\newcommand{\ep}{\varepsilon}
\title{Ordinary-energy costs of vacuum entanglement embezzlement}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
Entanglement embezzlement creates an entangled output by local controls while approximately returning the shared resource. We quantify its ordinary excitation-energy cost for one fixed vacuum of the chiral $U(1)$ current on a circle. Only the requested neutral output registers are added; the error $\ep$ is the purified distance from the target registers tensored with the \emph{entire original vacuum}. Write $\Lambda=\log(1+RE/\hbar v)$ for the optimal logarithmic energy. For Schmidt probabilities $(1-\delta,\delta/r,\ldots,\delta/r)$ and $B=\log[r(1-\delta)/\delta]$, we prove $\Lambda=\Theta_{b,\kappa}(B^2/\log[1+(\ep/\delta)^2])$ when $\delta$ is sufficiently small, $\delta B\ge b>0$, and $0<\ep\le\kappa\sqrt\delta$ with fixed $\kappa<1$. A real-moment converse and a charge-preserving discrete construction match uniformly, with no lower error cutoff. An exactly equal-entropy, equal-dimension, full-rank comparison shows that the target spectrum, not entropy alone, determines this cost. Maximally entangled targets obey $\Lambda=\Theta((\log d)^2/\ep^2)$. A separate four-mode binary construction makes the ordinary energy tend to zero as the allowed error approaches the product threshold at fixed target. The laws hold for separate, final, and two path-peak objectives. They are analytic results; the accompanying Lean evidence covers specified abstract and conditional finite statements, not the continuum energy theorems.
\end{abstract}
\vspace{0.6em}}]

\section{Introduction}\label{sec:intro}
A quantum-field vacuum can be an inexhaustible source of approximately extractable entanglement in the operational sense of embezzlement. This does not imply that extraction is cheap in ordinary energy. We ask: for one prescribed vacuum, a prescribed target, and a prescribed global return error, how much excitation must local controls create?

Van Dam and Hayden introduced finite-dimensional entanglement embezzlement~\cite{vanDamHayden}. Its operator-algebraic development identifies type-$\mathrm{III}_1$ factors as universal embezzlers and explains the role of quantum-field vacua~\cite{vanLuijkQFT,vanLuijkClassification}. Critical fermions supply concrete many-body realizations~\cite{criticalFermions}; Gaussian fermionic embezzlement admits explicit covariance-based constructions~\cite{keraGaussian}. These are existence and conversion results, not the ordinary-energy optimization studied here. In his work on circuit complexity, Schwartzman explicitly raises the separate question of minimal induced energy versus precision~\cite[p.~2, footnote~2]{schwartzman}. We give matched energy--accuracy laws in a fixed conformal model and specified target regimes, rather than a model-independent answer.

Energy-constrained extraction from many-body ground states was studied by B\'eny, Chubb, Farrelly, and Osborne~\cite{benyEnergy}, and partner-mode extraction in quadratic systems by Hackl and Jonsson~\cite{hacklJonsson}. Our task differs from extraction that may leave the field resource changed: the output must approximate the desired registers tensored with the \emph{same entire original vacuum}. The controls are a pair of local unitaries, without communication, measurement, postselection, or an independently supplied catalyst. We measure excitation of the rotation Hamiltonian, not modular energy, circuit complexity, or apparatus work. Closeness in state norm does not control the expectation of this unbounded Hamiltonian; a small high-energy component can carry substantial excitation.

The principal result concerns a dominant Schmidt probability and a broad rare tail. With one set of constants it resolves arbitrarily high precision and errors a fixed relative distance below the product threshold. The sharp order is for the \emph{logarithm} of the energy, so the physical energy is exponential in the displayed scale. An exactly equal-entropy, equal-dimension, full-rank comparison isolates target-spectral dependence within this fixed-vacuum task. A maximally entangled target supplies an independent baseline. A separate binary construction describes vanishing cost near the product threshold at fixed target; it is not an extension of the broad-tail law to its excluded boundary.

Spectral structure already matters in embezzling-family theory~\cite{leungWang,zanoniTheurerGour}; neither that observation nor the catalytic-return task is new here. The contribution is their quantitative connection to ordinary energy, with the stated operations and uniformity. Optimal pure-state local-unitary overlap reduces to sorted Schmidt data~\cite[Theorem~3, Eq.~(7)]{georgeChitambar}. The converse combines canonical fermionic split spectra~\cite{longoXu,tangXu} with Schatten--Besov estimates~\cite{peller} and real information moments. The construction combines rectangular-partition estimates~\cite{mpp} with discrete rank matching inside charge sectors. Crucially, it retains rank jumps, all target tails, and the cost of using the actual vacuum rather than an independent pure catalyst.

Section~\ref{sec:results} states the laws. Figures~\ref{fig:crossover}--\ref{fig:routes} illustrate the results and map their proofs. The appendices give the arguments and verification scope.

\clearpage
\section{Operational model and energy}\label{sec:model}
We work in the vacuum representation of the chiral $U(1)$ current on a circle of circumference $2\pi R$. With propagation speed $v$,
\begin{equation}\label{eq:H}
H=\frac{\hbar v}{R}L_0,\qquad L_0=\sum_{k\ge1}k a_k^\dagger a_k,\qquad L_0\Omega=0.
\end{equation}
The vacuum is unique and the first nonzero eigenvalue of $L_0$ is one. Alice and Bob act in the complementary open semicircles $I=(0,\pi)$ and $I'=(\pi,2\pi)$. Their only additional systems are the requested finite-dimensional output registers, initially $\ket{00}$, with zero Hamiltonian and trivial $U(1)$ gauge action. An admissible pair is
\begin{equation}\label{eq:controls}
U_A\in\calA(I)\bar\otimes M_d,\qquad
U_B\in\calA(I')\bar\otimes M_d.
\end{equation}
Each acts trivially on the other register. The controls commute. No field tensor-product decomposition across the semicircles is assumed; control complexity is unrestricted. The $a_k$ are bosonic current oscillators, distinct from the fermionic packet operators introduced later.

For a pure target $\ket\tau=\sum_{j=0}^{d-1}\sqrt{p_j}\ket{jj}$, define the root fidelity and error by
\begin{equation}\label{eq:error}
\begin{aligned}
F&=\abs{\braket{\Omega\otimes\tau}{U_AU_B(\Omega\otimes\ket{00})}},\\
\ep(U_A,U_B)&=\sqrt{1-F^2}.
\end{aligned}
\end{equation}
For unit vectors, write $\pd(\psi,\phi)=\sqrt{1-|\braket\psi\phi|^2}$ for purified distance. This equals the half trace distance of the pure states and is the error used here. It tests the untouched field complement as well as the modes used by the controls. Agreement of the output marginal alone is not enough. A phase-aligned vector distance $d_{\rm vec}$ implies purified error at most $d_{\rm vec}$; exactly, $d_{\rm vec}^2=2(1-\sqrt{1-\ep^2})$. We reserve $\zeta$ for purified error in the split spectral comparison.

For a nonnegative self-adjoint operator $K$, use its extended closed form
\begin{equation}
\qform K\psi=\norm{K^{1/2}\psi}^2\in[0,\infty],
\end{equation}
with value $+\infty$ outside the form domain. Writing $\eta_0=\Omega\otimes\ket{00}$ and $e_X=\qform{L_0}{U_X\eta_0}$ for $X=A,B$, the separate and final dimensionless energies are
\begin{equation}\label{eq:energies}
\begin{aligned}
e_{\rm sep}(U_A,U_B)&=\qform{L_0}{U_A\eta_0}+\qform{L_0}{U_B\eta_0},\\
e_{\rm fin}(U_A,U_B)&=\qform{L_0}{U_AU_B\eta_0}.
\end{aligned}
\end{equation}
The endpoint optima $E_{\rm sep}$ and $E_{\rm fin}$ are $(\hbar v/R)$ times the respective infima at error at most $\ep$. Let $\Gamma_{\rm prod}(\tau,\ep)$ be the strongly continuous paths $(U_A(t),U_B(t))$, $t\in[0,1]$, in the \emph{fixed} laboratory algebras, from $(1,1)$ to an endpoint of error at most $\ep$. In the two-stage subset $\Gamma_{\rm seq}$, one party finishes before the other begins; either order is allowed. For $j\in\{\mathrm{seq},\mathrm{prod}\}$, set
\begin{equation}\label{eq:pathcost}
E_j(\tau,\ep)=\frac{\hbar v}{R}
\inf_{\Gamma_j(\tau,\ep)}\ \sup_{0\le t\le1}
\qform{L_0}{U_A(t)U_B(t)\eta_0}.
\end{equation}
Infinite peaks contribute $+\infty$. These are kinematic paths; free time evolution, apparatus Hamiltonians, duration, work, and power are not part of the model. Throughout,
\begin{equation}\label{eq:Lambda}
\Lambda_j(\tau,\ep)=\log\left(1+\frac{RE_j(\tau,\ep)}{\hbar v}\right),
\end{equation}
where $j\in\{\mathrm{sep},\mathrm{fin},\mathrm{seq},\mathrm{prod}\}$. All logarithms are natural. A law $\Lambda_j=\Theta(F)$ means exponential bounds on ordinary energy, not $E_j=\Theta(F)$:
\begin{equation}\label{eq:physicalscale}
\frac{\hbar v}{R}(e^{cF}-1)\le E_j\le
\frac{\hbar v}{R}(e^{CF}-1).
\end{equation}

The current net satisfies the locality, Haag duality, inner continuity, geometric modular action, positive-energy M\"obius covariance, and unique invariant-vacuum hypotheses used below. Under these hypotheses, arbitrary controls in~\eqref{eq:controls} obey
\begin{equation}\label{eq:additivity}
\qform{L_0}{U_AU_B\eta_0}=\qform{L_0}{U_A\eta_0}+\qform{L_0}{U_B\eta_0}
\end{equation}
in $[0,\infty]$. In particular, finite final energy cannot hide two infinite separate energies. Appendix~\ref{app:domains} gives the domain argument, using Ceyhan--Faulkner's complementary-cocycle energy bound~\cite[Lemma~2]{ceyhanFaulkner}. Neither commutation nor positivity alone proves this assertion. It transfers the lower bounds to final and peak costs. The explicit upper constructions have positive collars and bounded energy commutators, so their final-energy bounds can also be verified directly. In particular,
\begin{equation}\label{eq:hierarchy}
E_{\rm sep}=E_{\rm fin}\le E_{\rm prod}\le E_{\rm seq}.
\end{equation}
The inequalities follow from endpoint inclusion and nested path classes; equality of the optimal peak costs is not asserted.

\section{The energy--accuracy laws}\label{sec:results}
\subsection{The main result: a matched broad-tail crossover}
Consider the $(r+1)$-dimensional target
\begin{equation}\label{eq:rare}
\ket{\tau_{\delta,r}}=\sqrt{1-\delta}\ket{00}
 +\sqrt{\frac\delta r}\sum_{j=1}^r\ket{jj},
\end{equation}
and put
\begin{equation}\label{eq:scales}
B=\log\frac{r(1-\delta)}\delta,\quad
L=\log\frac1\delta,\quad x=\frac\ep\delta,\quad g=\log(1+x^2).
\end{equation}
Doing nothing has error $\sqrt\delta$. The condition below keeps a fixed relative margin from that threshold.

\begin{theorem}[Uniform broad-tail law]\label{thm:crossover}
Fix $b>0$ and $0<\kappa<1$. There are $\delta_0,c,C>0$, depending only on $b,\kappa$ and the fixed model, such that for every integer $r\ge1$ and
\begin{equation}\label{eq:region}
0<\delta\le\delta_0,\qquad \delta B\ge b,\qquad
0<\ep\le\kappa\sqrt\delta,
\end{equation}
one has, for every objective $j$,
\begin{equation}\label{eq:crossover}
c\frac{B^2}{\log[1+(\ep/\delta)^2]}
\le\Lambda_j(\tau_{\delta,r},\ep)
\le C\frac{B^2}{\log[1+(\ep/\delta)^2]}.
\end{equation}
Again the lower bound applies to each party separately.
\end{theorem}
\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/crossover_shape.pdf}
\caption{The crossover function in \eqref{eq:crossover} and its small- and large-$x$ asymptotes. The dotted vertical line marks $x=1$. The factor $B^2$ and unspecified theorem constants are omitted. This is not a calibrated energy curve. The physical window requires $\delta B\ge b$ and $0<x\le\kappa/\sqrt\delta$, not every plotted $x$ for a fixed target.}\label{fig:crossover}
\end{figure}

There is no lower positive cutoff on $\ep$ and no fixed accuracy exponent. The constants need not remain bounded as $b\downarrow0$ or $\kappa\uparrow1$. The broad-tail hypothesis requires
\[
r\ge\frac{\delta}{1-\delta}\exp(b/\delta).
\]
Thus the rare tail has exponentially many components as $\delta\downarrow0$; the theorem does not cover fixed $r$ in that limit.

The squared separation $B^2$ measures the distance between the dominant and rare \emph{log-probability} scales. The denominator describes how much of that separation the allowed error can conceal. For $\ep\ll\delta$, the logarithmic cost is $\Theta(\delta^2B^2/\ep^2)$; at $\ep=c\delta$ it is $\Theta(B^2)$. Intermediate scales remain resolved: $\ep=\delta L^q$ gives $\Theta(B^2/\log L)$ for fixed $q>0$, whereas $\ep=\delta\exp(\sqrt L)$ gives $\Theta(B^2/\sqrt L)$. For fixed $1/2\le\alpha<1$ and $\ep=\kappa\delta^\alpha$, the order is $B^2/L$. These are consequences of the uniform statement, not an interpolation used to prove it.

\begin{table*}[t]
\caption{The proved regimes. $\Lambda_j=\log(1+RE_j/\hbar v)$; the four objectives are specified in Section~\ref{sec:model}. Constants refer to the fixed current model. The binary threshold estimate is an upper bound, not a matched law.}\label{tab:regimes}
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.19\textwidth}p{0.35\textwidth}X@{}}
\toprule
Target & Material restrictions & Conclusion\\
\midrule
Broad rare tail $\tau_{\delta,r}$ & $\delta B\ge b>0$; $0<\ep\le\kappa\sqrt\delta$; fixed $\kappa<1$; sufficiently small $\delta$ & $\Lambda_j=\Theta_{b,\kappa}(B^2/\log[1+(\ep/\delta)^2])$\\[3pt]
Maximally entangled $\Phi_d$ & $d\ge2$; uniformly small $\ep>0$ & $\Lambda_j=\Theta((\log d)^2/\ep^2)$\\[3pt]
Binary $\tau_{\delta,1}$ & $0<\delta\le1/4$; $\ep^2=(1-\eta)\delta$; $0<\eta\le1/8$ & $RE_j/\hbar v\le C\eta(1+L)e^{C\delta^{-1/4}}$\\[3pt]
Product threshold & $\ep\ge\sqrt\delta$ for $\tau_{\delta,r}$ & Zero cost; the identity controls suffice\\
\bottomrule
\end{tabularx}
\end{table*}

\Needspace{15\baselineskip}
\subsection{A maximally entangled baseline}
Let $\Phi_d=d^{-1/2}\sum_{j=0}^{d-1}\ket{jj}$.
\begin{theorem}[Maximally entangled outputs]\label{thm:maxent}
There are constants $c,C,\ep_0>0$ of the fixed current model such that, for all integers $d\ge2$, all $0<\ep\le\ep_0$, and each objective $j$ in Section~\ref{sec:model},
\begin{equation}\label{eq:maxent}
c\frac{(\log d)^2}{\ep^2}\le\Lambda_j(\Phi_d,\ep)
\le C\frac{(\log d)^2}{\ep^2}.
\end{equation}
The lower bound already holds, with adjusted constants, for each party's separate energy individually.
\end{theorem}
The constants are uniform in the output dimension. The lower proof does not assume that the other party has finite separate energy. The upper controls preserve local fermion occupation number in the packet realization, but need not be Gaussian. This ensures gauge invariance; it is not conservation of bosonic current-oscillator occupation.

\subsection{Equal entropy does not fix the cost}\label{sec:equalentropy}
The spectral effect persists after fixing entropy, dimension, and full Schmidt rank exactly. Set $r_m=2^m$ and $d_m=r_m+1$. Choose $\delta_m$ from
\begin{equation}\label{eq:entropyroot}
h_2(\delta_m)+\delta_m m\log2=\log2,
\end{equation}
using the small root, where $h_2(t)=-t\log t-(1-t)\log(1-t)$. Let $p_m$ be the probability list in~\eqref{eq:rare}. Then $\delta_m\sim1/m$, $B_m\sim m\log2$, and $\delta_mB_m\to\log2$.

For a comparison list of the same length, put $\xi_m=m^{-4}$, $t_m=2^m-1$, and
\begin{equation}\label{eq:nearbell}
q_m=\left(\frac{(1-\xi_m)(1+y_m)}2,
\frac{(1-\xi_m)(1-y_m)}2,
\underbrace{\frac{\xi_m}{t_m},\ldots,\frac{\xi_m}{t_m}}_{t_m}\right),
\end{equation}
where $y_m>0$ is chosen so that $H(q_m)=\log2$. For all sufficiently large $m$ this is possible, and $y_m^2=\Theta(m^{-3})$. The corresponding pure state is at purified distance $\Theta(m^{-3/2})$ from a Bell pair embedded in the same output spaces.

\begin{corollary}[Exactly equal-entropy comparison]\label{cor:entropy}
Fix $a>0$ and $0<\kappa<1$. For all sufficiently large $m$ depending on $a$ and $\kappa$, uniformly over
$a\delta_m\le\ep_m\le\kappa\sqrt{\delta_m}$, write $x_m=\ep_m/\delta_m$. For each objective $j$,
\begin{equation}\label{eq:entropyratio}
\begin{aligned}
\Lambda_j(q_m,\ep_m)&=\Theta(\ep_m^{-2}),\\
\frac{\Lambda_j(p_m,\ep_m)}{\Lambda_j(q_m,\ep_m)}
&=\Theta_{a,\kappa}\!\left(\frac{x_m^2}{\log(1+x_m^2)}\right).
\end{aligned}
\end{equation}
Both lists have entropy $\log2$, dimension $d_m$, and rank $d_m$ exactly.
\end{corollary}
\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/equal_entropy_spectra.pdf}
\caption{The two Schmidt-probability lists in Corollary~\ref{cor:entropy}, illustrated at $m=8$ ($d_m=257$). Both have entropy $\log2$ and full rank; one has a broad rare tail, the other is close to a Bell pair. The plotted roots are computed numerically from the exact entropy equations. This illustrates the target geometry, not a finite-$m$ energy prediction or optimal constants.}\label{fig:entropy}
\end{figure}

The ratio concerns \emph{logarithmic} energy optima, not energies. It stays of order one for bounded $x_m$ and diverges when $x_m\to\infty$ in the displayed window. The near-Bell perturbation is paid in the accuracy budget; it is $o(\ep_m)$ there. Appendix~\ref{app:entropy} gives the construction and the two triangle-inequality comparisons. No claim is made for this fixed comparison family at $\ep_m\ll\delta_m$. For example, at $\ep_m=\kappa\sqrt{\delta_m}$ the ratio in~\eqref{eq:entropyratio} is $\Theta(m/\log m)$. This is a consequence of the corollary for large $m$, not a calibrated ratio of ordinary energies.

\begin{figure*}[t]
\centering
\input{figures/proof_routes}
\caption{The two analytic routes to the broad-tail law. The converse relaxes the allowed algebra only after a controlled interval motion; the construction returns to the original vacuum before estimating operational error. The binary threshold protocol instead evaluates its original-reference overlap directly (Section~\ref{sec:threshold}). None of these continuum routes is supplied by the conditional Lean endpoint.}\label{fig:routes}
\end{figure*}

\section{Why the lower bound sees the rare tail}\label{sec:lower}
Figure~\ref{fig:routes} shows the proof architecture. The lower route bounds the information spread accessible at a given energy; the upper route builds a source with enough spread and realizes its matching by allowed controls. In the construction, logarithmic-coordinate length $\ell\asymp n$ corresponds to an exponentially small physical collar and an energy bound exponential in $n$. This is why the matching scale $n\asymp B^2/g$ becomes a \emph{logarithmic} energy law.

\subsection{Energy produces a split spectral budget}
The complex-fermion realization is useful both for bounding arbitrary current controls and for constructing allowed ones. Bischoff and Tanimoto identify the $U(1)$ fixed subnet with the current net on its neutral vacuum sector~\cite[Proposition~3.8]{bischoffTanimoto}. A local current unitary therefore has a faithful gauge-invariant lift with the same vacuum energy. Since this lift is even, it commutes with the \emph{full} opposite fermion algebra. This permits a type-I relaxation in the lower bound. It does not permit charge-changing physical controls in the upper bound.

Move Alice's interval slightly inward by a M\"obius transformation of size $s$. Its generator $G$ satisfies $|G|\le L_0$ as forms in the current representation. Hence
\begin{equation}\label{eq:move}
\norm{(e^{isG}-1)\psi}^2\le 2s\qform{L_0}\psi.
\end{equation}
Taking $s$ of order $\ep^2/(1+e_A)$ changes the global vector by only a controlled fraction of the error budget. The new interval has collar width comparable to $s$.

The canonical intermediate type-I factor has a vacuum density operator $\rho_s$ whose spectrum is a product-Bernoulli list. The canonical projection formula of Tang and Xu, together with the Schatten--Besov estimate, yields
\begin{equation}\label{eq:splitfractional}
\sum_\nu[\theta_\nu(1-\theta_\nu)]^{3/4}
\le C\left(1+\log\frac1s\right),
\end{equation}
where the $\theta_\nu$ are the one-particle occupation eigenvalues. If $S=-\log\lambda$ is the information random variable of the full density spectrum, this implies
\begin{equation}\label{eq:mgf}
\log\E e^{t(S-\E S)}\le A t^2\quad (|t|\le1/8),
\end{equation}
with
\begin{equation}\label{eq:budget}
A\le C\left[1+\log\frac{1+e_A}{\ep^2}\right].
\end{equation}
Appendix~\ref{app:split} supplies the quantitative projection and moment estimates. This is stronger than a finite-entropy or finite-varentropy statement. Finite variance alone does not imply~\eqref{eq:mgf}.

\subsection{Complete spectra and real moments}
Let $\lambda$ be the complete normalized Schmidt-probability list of the split vacuum. The desired target changes it to $\lambda\otimes p$. We compare complete lists, padding zeros where necessary, rather than truncating the target tail. For finite lists, the largest local-unitary overlap is the sorted root overlap~\cite{georgeChitambar}. For countable lists, the argument uses bounds valid for every padded-list bijection and the complete Schmidt expansion. It does not assume an optimizing infinite permutation, nor try to place infinitely many zeros after infinitely many positive entries.

For $0<t<1/2$, write $Z_\lambda(t)=\sum_i\lambda_i^{1-t}$. If a matching to $q$ has root overlap $F$ and both $2t$ moments are finite, a power-difference estimate gives
\begin{equation}\label{eq:powercontinuity}
\begin{split}
|Z_q(t)-Z_\lambda(t)|\le{}&(2-2t)\sqrt{2(1-F)}\\
&\times\sqrt{Z_\lambda(2t)+Z_q(2t)}.
\end{split}
\end{equation}
Tensor-product factorization and~\eqref{eq:mgf} then imply, for a spectral error $\zeta$ and $0<t\le1/16$,
\begin{equation}\label{eq:momenttest}
\zeta\ge\frac{(Z_p(t)-1)e^{-2At^2}}
{2\sqrt{2(1+Z_p(2t))}}.
\end{equation}
The real moments avoid periodicity of characteristic functions. Their existence is paid by~\eqref{eq:splitfractional}, rather than inferred from varentropy.

For the rare target, $Z_p(t)=e^{a_0t}(1-\delta+\delta e^{Bt})$, where $a_0=-\log(1-\delta)$. In the range where $\delta e^{2Bt}\le1$, the doubled choice
\begin{equation}
t=\frac{2\log(1+16\zeta/\delta)}B
\end{equation}
inverts~\eqref{eq:momenttest} to give $A\ge cB^2/\log[1+(\zeta/\delta)^2]$. Near the largest allowed relative errors this choice would make the second target moment too large. There we use a complementary rank-tail test: with $\zeta<\sqrt\delta$, some one-sided information tail at every $T<B/2$ has mass at least
\begin{equation}\label{eq:tailnecessary}
\frac{(\sqrt\delta-\zeta)^2}{1+\delta-2\zeta\sqrt\delta}.
\end{equation}
The exponential-moment bound then forces $A\ge c_\kappa B^2/L$. In the range where it is used, $\log[1+(\zeta/\delta)^2]$ is comparable to $L$. Appendix~\ref{app:lower} joins the two estimates without a gap.

The interval motion can be chosen so that $\zeta\le c_\kappa\ep$ and $\zeta\le\kappa'\sqrt\delta$ for a fixed $\kappa'<1$. Combining the spectral lower bound with~\eqref{eq:budget} leaves a subtractive $O(1+\log(1/\ep))$ term. It is uniformly absorbed: if $T=\log(1/\ep)$, then in~\eqref{eq:region}
\begin{equation}\label{eq:absorb}
gT\le2(L+1)^2,\qquad B\ge b/\delta.
\end{equation}
Thus $gT/B^2\to0$ uniformly, even at arbitrarily small errors. The argument applies independently to Alice and Bob.

For a maximally entangled target, one can instead use the characteristic function of $S-\E S$. The target shift is exactly $\log d$. A small test frequency, chosen using both the source variance and $\log d$, avoids phase wrapping and forces $V+1\ge c(\log d)^2/\zeta^2$. The same collar argument proves the lower half of Theorem~\ref{thm:maxent}.

\section{A charge-preserving construction}\label{sec:upper}
\subsection{Finite packets inside the actual vacuum}
In logarithmic half-line coordinates the fermionic vacuum is represented by the Hardy projection with multiplier
\begin{equation}\label{eq:hardy}
\mathsf P(k)=\frac12
\begin{pmatrix}
1+\tanh(\pi k)&i\sech(\pi k)\\
-i\sech(\pi k)&1-\tanh(\pi k)
\end{pmatrix}.
\end{equation}
Choose $n$ cosine-window packets on each side, supported in $[-\ell,\ell]$ with $\ell=10n$, at equally spaced carriers. They are exactly orthonormal. The compression $Q$ of the actual vacuum covariance is compared with the rank-$n$ projection $P_c$ obtained by sampling~\eqref{eq:hardy} at the carriers. If $C_n$ is its pure Slater vector, then
\begin{equation}\label{eq:packeterror}
\langle C_n,\rho C_n\rangle\ge1-\nu,
\qquad \nu\le\frac{n\pi^4}{8\ell^2}.
\end{equation}
This is an inequality, not an exact equality. Projecting the actual vector onto $C_n$ is used only to define a mathematical reference $C_n\otimes\xi_n$. Its vector distance from the original vacuum is at most $\sqrt{2\nu}$. The same physical controls must act on both vectors, so the error budget pays twice this distance. No projection is performed in the protocol.

The packets have one square-integrable derivative and positive support collars. Their local CAR matrix units have bounded commutators with $L_0$. A crude but sufficient matrix-unit count gives
\begin{equation}\label{eq:energyupper}
\log(1+e_A+e_B)\le Cn+2\log d+C\log(n+1).
\end{equation}
This sufficient upper estimate retains the output dimension even though its Hamiltonian is zero; that dependence must be absorbed below. It is not itself a lower bound on the price of a larger register. Fermion-number-preserving finite-mode unitaries are gauge invariant and lie in the current observable algebra. Principal local logarithms give fixed-laboratory paths with the same order of peak-energy bound. Appendix~\ref{app:packets} records the construction and its error and energy estimates.

\subsection{Discrete Schmidt matching within charge sectors}
Conditioned on Alice's particle number $q$, and with a harmless reversal of mode labels, the Slater probabilities have the form
\begin{equation}\label{eq:qsector}
\begin{gathered}
\lambda_S=Z^{-1}e^{-h\sigma(S)},\qquad
\sigma(S)=\sum_{j\in S}j-\frac{q(q+1)}2,\\
h=\gamma/n,\qquad \gamma=4\pi^2/10.
\end{gathered}
\end{equation}
Here $S\subset\{1,\ldots,n\}$ has size $q$. Bob has the complementary configuration. Most probability lies in sectors with $q/n$ in a fixed compact subinterval of $(0,1)$; the remaining mass is exponentially small. Sorting and matching separately within each sector yields a direct-sum pair of number-preserving unitaries. It is a coherent operation, not a measurement of charge.

The multiplicity $D(s)$ of the integer level $s$ is a coefficient of a Gaussian binomial, and $N(s)=\sum_{j\le\lfloor s\rfloor}D(j)$ is its cumulative count. Melczer--Panova--Pemantle asymptotics control these counts in the compact-aspect interior regime~\cite{mpp}. Their consecutive-difference estimate is particularly useful: an absolute local-probability difference of order $n^{-4}$, divided by a central probability of order $n^{-2}$, gives the needed relative order $n^{-2}$. A leading local central limit approximation alone would not justify the signed inverse-count estimate.

For the rare target, the target count at a dominant-component threshold $t$ is \emph{exactly}
\begin{equation}\label{eq:targetcount}
K_*(t)=N(t)+rN(t-B/h).
\end{equation}
The relative rare count is small in the central window, but cannot simply be discarded. Locating the matched rank first and only then expanding~\eqref{eq:targetcount} retains the cancellation between $\log(1-\delta)$ and the rare contribution. With
\begin{equation}\label{eq:nsizing}
n=\left\lceil\frac{KB^2}{g}\right\rceil,\qquad v_*=\frac{B^2}{n},
\end{equation}
the conditional squared Hellinger error is bounded by
\begin{equation}\label{eq:sectorerror}
C\delta^2(v_*+v_*^2)e^{Cv_*}+\frac C{n^2}+C\ep^6.
\end{equation}
Both target tails, including target mass beyond the finite source support, are included. The exponential factor is retained because $v_*$ need not stay bounded.

For $K\ge\max(1,2C)$, the elementary sizing inequality
\begin{equation}\label{eq:sizing}
\frac{(v_*+v_*^2)e^{Cv_*}}{e^g-1}
\le\frac{1+3/K}{K}
\end{equation}
pays the leading error term. Furthermore $g\le(\ep/\delta)^2$ and $\delta B\ge b$ give
\begin{equation}\label{eq:referencepaid}
n\ge\frac{Kb^2}{\ep^2}.
\end{equation}
This pays the actual-vacuum/reference error in~\eqref{eq:packeterror}. Finally, $\log(r+1)\le B+C$ is absorbed into $O(n)$ in~\eqref{eq:energyupper}. Appendix~\ref{app:counting} proves the discrete estimates and both tail bounds. This completes the upper half of Theorem~\ref{thm:crossover}. The maximally entangled construction uses the same packet and charge-sector framework, with repeated target probabilities and $n$ of order $(\log d)^2/\ep^2$.

\section{Approaching the product threshold}\label{sec:threshold}
The broad-tail theorem keeps $\kappa<1$ fixed. It says nothing uniform about the boundary where the identity controls become admissible. A distinct result applies to binary targets. Here again $L=\log(1/\delta)$.

\begin{theorem}[Binary onset from the actual vacuum]\label{thm:threshold}
For $0<\delta\le1/4$, $0<\eta\le1/8$, and $\ep^2=(1-\eta)\delta$, the binary target $\tau_{\delta,1}$ admits controls using two existing field modes per party and the two requested output qubits such that
\begin{equation}\label{eq:thresholdenergy}
\frac{RE_j(\tau_{\delta,1},\ep)}{\hbar v}
\le C\eta(1+L)\exp(C\delta^{-1/4}).
\end{equation}
The bound holds for all four energy objectives. At each fixed $\delta$, the optimum energy consequently tends to zero as $\ep\uparrow\sqrt\delta$.
\end{theorem}
The modes depend on $\delta$. The exponent $1/4$ belongs to this sufficient upper bound; it is not a known optimum. The limit is not uniform over arbitrary joint limits of $\delta$ and $\eta$. The covered range $\sqrt{7/8}\le\ep/\sqrt\delta<1$ is far from the high-precision scale $\ep\asymp\delta$.

\subsection{A signed response with no fixed reference penalty}
Let $\alpha=\sqrt{1-\delta}$, $\beta=\sqrt\delta$, $p=\beta/4$. In the mode order $A_1,A_2,B_1,B_2$, suppose the actual marginal is gauge-invariant quasifree, with the \emph{full Wick property}, covariance $Q_{ij}=\tr(\rho c_j^\dagger c_i)$, and
\begin{equation}\label{eq:Pc}
P_c=\begin{pmatrix}
\diag(1-p,p)&i\sqrt{p(1-p)}I_2\\
-i\sqrt{p(1-p)}I_2&\diag(p,1-p)
\end{pmatrix},
\end{equation}
\begin{equation}\label{eq:Qclose}
\norm{Q-P_c}\le a\le p/32.
\end{equation}
Writing $f_{X,i}$ for the fermionic packet annihilators, define the local, number-preserving partial isometries
\begin{equation}\label{eq:Tcontrols}
T_A=f_{A,1}^\dagger f_{A,2},\quad T_B=-f_{B,2}^\dagger f_{B,1},\quad
P_X=T_X^\dagger T_X
\end{equation}
and the output-controlled rotations
\begin{equation}\label{eq:Urotation}
U_X(t)=\exp\!\left[t(T_X\otimes\ket1\bra0-T_X^\dagger\otimes\ket0\bra1)\right].
\end{equation}
The minus sign in $T_B$ compensates the fixed fermionic phase. It is not selected using an ensemble label.

For $s=\sin t$, $u=1-\cos t$, the \emph{original full-reference} amplitude is exactly
\begin{equation}\label{eq:signedz}
z=\alpha[1-u(p_A+p_B)+u^2p_{AB}]+\beta s^2c,
\end{equation}
where $p_X=\tr(\rho P_X)$, $p_{AB}=\tr(\rho P_AP_B)$, and $c=\tr(\rho T_AT_B)$. This is an application of the fixed-reference trace-overlap identity, familiar from entanglement fidelity~\cite[Sec.~4.2]{schumacher}; it does not optimize or replace the reference.

Set $P=(p_A+p_B)/2$ and $D=P-p_{AB}$. Commuting-projector positivity gives $0\le D\le P$, so
\begin{equation}\label{eq:gain}
\Rea z-\alpha=s^2(\beta\Rea c-\alpha P)-\alpha u^2D.
\end{equation}
Wick's rule and~\eqref{eq:Qclose} give $P\le(11/10)p^2$ and $\Rea c\ge(17/20)p$. Since $u^2\le s^2$ for $0\le t\le\pi/2$,
\begin{equation}\label{eq:positivegain}
\Rea z-\alpha\ge\frac3{40}\delta s^2.
\end{equation}
Taking $s^2=8\eta$ proves $1-|z|^2\le(1-\eta)\delta$. There is no additive error independent of $t$. In particular, the controls become the identity at $\eta=0$.

Covariance closeness and gauge invariance alone are insufficient: a small non-Gaussian admixture in the rare joint configuration preserves~\eqref{eq:Qclose} but can destroy the gain. The full Wick hypothesis is therefore material. Appendix~\ref{app:binary} gives the exact minors, a counterexample to the weakened hypothesis, and the physical realization.

\subsection{Ordinary energy of the four-mode protocol}
Exactly orthogonal cosine packets with carriers $\pm k$ realize~\eqref{eq:Qclose}, where
\begin{equation}\label{eq:binarylength}
k=\frac1{2\pi}\log\frac{1-p}p,
\qquad \ell=O(\delta^{-1/4}).
\end{equation}
The actual Hardy compression error is $O(\ell^{-2})$ in operator norm, including sparse integer carrier grids. The proof uses only one derivative of the packets; it does not assume a finite fourth Fourier moment.

Their ordinary rotation-energy derivative costs $Ce^\ell(1+k+1/\ell)$. For each party the exact excitation is
\begin{equation}\label{eq:rotationenergy}
e_X(t)=u^2\qform{L_0}{P_X\Omega}+s^2\qform{L_0}{T_X\Omega}.
\end{equation}
There is no term linear in $u$, because $L_0\Omega=0$. This proves~\eqref{eq:thresholdenergy}, including the carrier cost $k=O(1+L)$. Positive collars imply final-energy additivity directly. Monotonically increasing angles make both the sequential and simultaneous path peaks equal to the final sum.

For comparison, the vacuum spectral gap gives the elementary lower bound
\begin{equation}\label{eq:gaplower}
e_{\rm sep}\ge\frac{(\sqrt\delta-\ep)^2}{2}
=\frac\delta2(1-\sqrt{1-\eta})^2
\ge\frac{\delta\eta^2}{8}.
\end{equation}
This is far from the upper bound. Transferring it to unrestricted final controls uses the domain hypotheses of~\eqref{eq:additivity}; the explicit upper construction does not need that transfer.

\section{Discussion}\label{sec:discussion}
The main law distinguishes entropy from the spectral information needed at a specified accuracy. Equal entropy, rank, and dimension do not fix the ordinary-energy cost, even with a single prescribed vacuum resource. This does not contradict the usefulness of entropy for other conversion tasks. It identifies a different optimization problem: local unitary extraction with full global return and an unbounded physical Hamiltonian.

The proof also distinguishes three approximation problems. A spectral matching estimate concerns a complete pure comparison state; a covariance estimate concerns the actual finite-mode marginal; and the operational error concerns the original field purification. The broad-tail construction pays the comparison-state distance explicitly. The binary threshold construction instead calculates the signed response of the actual marginal, which vanishes continuously with the control angle. Neither method implies a general rule suppressing arbitrary defects by the target's rare mass.

The crossover has a familiar statistical ingredient: Hellinger distances of sparse mixtures can pass between different accuracy regimes~\cite{caiWu}. We use this as context, not as a physical converse. Likewise, the diffusive-hydrodynamic embezzlement analysis of Zhang, Liu, and Chen uses spectral Gaussian scaling and LOCC transformations~\cite{zhangDiffusive}; its fixed scaled-error limit does not supply the relative, microscopic, uniform estimates required here. The exact rank shifts and source/target tail accounting are what allow arbitrarily small errors in~\eqref{eq:region}.

Several boundaries remain. The broad-tail constants are not controlled as $\kappa\uparrow1$. The binary threshold theorem neither covers growing $r$ nor resolves the fixed-$r$ high-precision benchmark $\ep\asymp\delta$. The accompanying DRE8 report gives unmatched bounds $L^2\lesssim\Lambda_j\lesssim\delta^{-1}L^6$ for fixed $r$ and $\ep=\kappa_0\delta$, with fixed $0<\kappa_0<1$ and sufficiently small $\delta$ (Appendix~\ref{app:verification}). The threshold upper exponent is not known to be optimal. These are limitations of the stated results, not regimes filled in by interpolation. Results for other nets are outside this article; the supporting deferred-findings note is not used as a proof input here.

A related but distinct notion of preparation cost concerns local operator norm and postselection, controlled by signed modular energy~\cite{blancoRomeroModular}. That objective is not the nonnegative rotation energy minimized here. Across these tasks, the operations, the reference-return requirement, and the Hamiltonian must be specified before costs can be compared.

\section{Evidence and reproducibility}\label{sec:verification}
The energy laws are analytic theorems with proofs in Appendices~\ref{app:split}--\ref{app:domains}. The supplied Lean evidence covers abstract complete-list spectral results and a conditional finite full-Wick, common-control, original-reference bound. It does \emph{not} verify the canonical split estimates, real-moment crossover, continuum realization, physical energy bounds, or unrestricted domain theorem. 

Each of the two saved six-program replays passed a total of 11,000 assertions. These are finite and numerical checks, including non-interval-certified quadrature, not proofs of the continuum or uniform asymptotic results. No fresh Lean build was performed. Appendix~\ref{app:verification} states the conditional endpoint and preserves the distinction between the historical verifier's raw \texttt{FAIL} status and the separate acceptance of its partial compiler evidence. Sources, receipts, and reproduction commands accompany the article.

\section*{Research transparency and availability}
Mark Gladden directed this research at EQP AI. AI systems contributed substantively to hypotheses, derivations, criticism, formalization, code, literature comparison and writing. These internal passes are not external human peer review. Appendix~\ref{app:verification} records contributions and acknowledgments.

The private package includes editable sources, lineage, Lean evidence and numerical receipts. Public deposition and a portable Lean rebuild remain pending.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\Alph{section}\arabic{equation}}
\renewcommand{\theHequation}{\Alph{section}.\arabic{equation}}
\section{Canonical split spectra and the energy-to-collar estimate}\label{app:split}
\setcounter{equation}{0}
This appendix records the analytic bridge from the physical current model to the spectral budget. The external inputs are the current--fermion identification~\cite{bischoffTanimoto}, the canonical fermionic split projection~\cite{longoXu,tangXu}, and the Schatten--Besov characterization for Hankel operators~\cite{peller}. None of these references is being credited with the operational energy laws of this paper.

\subsection{A quantitative fractional-trace estimate}
Let $P_H$ be the Hardy projection on the circle. If a periodic Lipschitz symbol $f$ satisfies $\norm f_\infty\le F$, total variation at most $T$, and $\norm{f'}_\infty\le M$, then
\begin{equation}\label{eq:besovdiff}
\norm{f(\cdot+t)-f}_p^p\le Tt\min(2F,Mt)^{p-1},\qquad 1<p<2.
\end{equation}
The $L^1$ translation bound follows from bounded variation; interpolate it with the displayed $L^\infty$ bound. Peller's theorem uses the one-sided Fourier projection of the symbol for the relevant Hankel block. That Riesz projection is bounded on $L^p$ for $1<p<2$ and commutes with translations, so its $B^{1/p}_{p,p}$ finite-difference norm is bounded by the corresponding norm of $f$. The finite-difference characterization then gives
\begin{equation}\label{eq:pellerquant}
\norm{P_Hf(1-P_H)}_{S_p}^p
\le C_{p,F,T}\left[1+\int_0^\pi\frac{t\min(2F,Mt)^{p-1}}{t^2}\,dt\right]
\le C_{p,F,T}[1+\log(1+M)].
\end{equation}
The split at $t=2F/M$ proves the last estimate. This uses $p<2$, not merely Hilbert--Schmidt control, and avoids the endpoint $p=1$. The quantitative norm equivalence is the established Hankel theorem; the author survey~\cite[Theorem~4.1 and Sec.~5]{peller} states the characterization used here.

In the symmetric four-interval normalization of Tang and Xu~\cite[Sec.~2.3, Theorem~2.1]{tangXu}, write the collar parameter as $\eta>0$. The canonical one-particle projection is
\begin{equation}\label{eq:canonicalproj}
P_{12}=g+h\mathcal R,\qquad (\mathcal Rf)(z)=f(-z),\qquad [\mathcal R,P_H]=0.
\end{equation}
On the left collar $-\eta<\theta<0$, let $u=e^{i\beta(\theta)}$ be the branch in the inner interval determined by
\begin{equation}
u^2=\frac{e^{2i\theta}\cos\eta-e^{-i\eta}}
{e^{i\eta}e^{2i\theta}-\cos\eta}.
\end{equation}
Then
\begin{equation}
\beta'(\theta)=-\frac{\sin^2\eta}{|e^{2i\theta}-e^{-i\eta}\cos\eta|^2},\qquad
v(\theta)=\beta(\theta)-\theta,
\quad g=\frac{1+\cos v}2,\quad h=-\frac i2\sin v.
\end{equation}
The variable $v$ decreases from $\pi$ to zero. Extend by $g=1$ on the inner interval, $g=0$ on its opposite, $h=0$ outside the collars, and by the symmetries $g(-z)=1-g(z)$, $h(-z)=-h(z)$. Consequently
\begin{equation}\label{eq:symbolbounds}
0\le g\le1,\quad |h|\le\tfrac12,\quad
\operatorname{TV}(g)=\operatorname{TV}(h)=2,\quad
\norm{g'}_\infty,\norm{h'}_\infty\le\tfrac12\csc^2(\eta/2).
\end{equation}
Both symbols are continuous. Derivative jumps of $h$ at the collar endpoints do not invalidate Lipschitz regularity; no global second derivative is assumed.

Set $A=P_HP_{12}P_H$ on the Hardy space and $T=P_HP_{12}(1-P_H)$. Projection algebra gives
\begin{equation}
A(1-A)=TT^*,\qquad T=P_Hg(1-P_H)+P_Hh(1-P_H)\mathcal R.
\end{equation}
Applying~\eqref{eq:pellerquant} to the two symbols and using the Schatten triangle inequality yields, for every fixed $1/2<\gamma<1$,
\begin{equation}\label{eq:fractionaltrace}
\tr[A(1-A)]^\gamma\le C_\gamma[1+\log(1/\eta)].
\end{equation}
The canonical type-I vacuum density has the fermionic product-Bernoulli spectrum described in Refs.~\cite{longoXu,tangXu}. Its occupations $\theta_\nu$ are the eigenvalues of $A$, up to the symmetric replacement $\theta\leftrightarrow1-\theta$. Hence~\eqref{eq:fractionaltrace} gives the occupation sum in~\eqref{eq:splitfractional}; it introduces no additional doubling of the entropy convention.

\subsection{Information variance and exponential moments}
For one occupation $\theta$, put $q=\theta(1-\theta)$ and
\begin{equation}
\psi_\theta(t)=\log[\theta^{1-t}+(1-\theta)^{1-t}]-t h_2(\theta).
\end{equation}
The centered information log moment-generating function is $\psi_\theta$, with $\psi_\theta(0)=\psi_\theta'(0)=0$, and
\begin{equation}\label{eq:bernoullisecond}
\psi_\theta''(t)=\frac{q^{1-t}\log^2[\theta/(1-\theta)]}
{[\theta^{1-t}+(1-\theta)^{1-t}]^2}.
\end{equation}
For $|t|\le1/8$, the denominator is at least $2^{-1/4}$. Writing $z=|\log[\theta/(1-\theta)]|$, one has $q=(2\cosh(z/2))^{-2}\le e^{-z}$. It follows that
\begin{equation}
\psi_\theta''(t)\le2^{1/4}q^{3/4}z^2e^{-z/8}<64q^{3/4},
\qquad \psi_\theta(t)\le32q^{3/4}t^2.
\end{equation}
Endpoint occupations are deterministic. If $\mathcal A=\sum_\nu[\theta_\nu(1-\theta_\nu)]^{3/4}<\infty$, then $\sum h_2(\theta_\nu)<\infty$ as well. Nonnegative information partial sums converge almost surely and in $L^1$. Summing the finite-mode estimate and applying Fatou to the centered exponentials proves
\begin{equation}\label{eq:fullMGF}
\log\E e^{t(S-\mu)}\le32\mathcal A t^2,\qquad |t|\le1/8,\qquad \mu=\E S<\infty.
\end{equation}
With $A=32\mathcal A$, Chernoff's argument, using $|t|=\min(\sqrt{u/A},1/8)$, gives either one-sided tail estimate
\begin{equation}\label{eq:subgamma}
\Prb\{\pm(S-\mu)>2\sqrt{Au}+8u\}\le e^{-u}\qquad(u>0).
\end{equation}
The case $A=0$ is deterministic. Likewise
$\Var(S)=\sum\theta_\nu(1-\theta_\nu)\log^2[\theta_\nu/(1-\theta_\nu)]\le C\mathcal A$.

This moment input cannot be replaced by finite varentropy alone. A normalized list proportional to $1/[j(\log j)^5]$, $j\ge2$, has finite mean information and finite centered log-square moment, but $\sum_j\lambda_j^{1-t}=\infty$ for every $t>0$, by the integral test.

\subsection{Current controls, geometry, and ordinary energy}
The restriction of the local gauge-fixed fermion algebra to its neutral vacuum cyclic subspace is the current algebra~\cite[Proposition~3.8]{bischoffTanimoto}. It is faithful: an element acting as zero there annihilates the separating vacuum in the full local representation. Thus a current unitary lifts to a gauge-invariant fermionic unitary and preserves its vacuum energy. Bob's even lift commutes with every operator of the opposite fermion algebra, including its odd operators. After shrinking Alice's interval, an ordinary type-I factor can therefore be inserted between her algebra and the unshrunk fermion algebra; Bob lies in its ordinary commutant.

The M\"obius flow generated by $\cos\theta$ sends $I$ to $(a_s,\pi-a_s)$, where
\begin{equation}
a_s=\arcsin(\tanh s)=\arctan(\sinh s),\qquad
\eta(s)=2\arcsin(\tan(a_s/2))\asymp s.
\end{equation}
The second equality matches the cross ratios to the symmetric collar normalization above. M\"obius covariance and vacuum invariance preserve the canonical density spectrum. The current representation decomposes into the invariant vacuum and positive discrete-series components of lowest weight at least one. The Casimir estimate on a finite-energy core, followed by closure, gives $|G|\le L_0$ for the flow generator. Spectral calculus then gives
\begin{equation}
\norm{(e^{isG}-1)\psi}^2\le 2s\langle\psi,|G|\psi\rangle\le2s\qform{L_0}\psi.
\end{equation}
Conjugating Alice's unitary by this vacuum-preserving flow changes her prepared vector by this amount. Since Bob commutes with both versions of Alice's control, it changes the full output by the same norm, independently of Bob's energy. Choose $s=c\ep^2/(1+e_A)$, with $c$ small enough to allocate a specified fraction of the error budget. Equations~\eqref{eq:fractionaltrace}--\eqref{eq:fullMGF} then imply~\eqref{eq:budget}, with constants independent of the neutral output dimension. This proves the bridge used in both lower bounds.

\section{Complete-list spectral converses}\label{app:lower}
\setcounter{equation}{0}
\subsection{Real power sums and the uniform inversion}
For normalized lists $\lambda,q$ on one finite or countable index set, let $F=\sum_i\sqrt{\lambda_iq_i}$ and $\zeta=\sqrt{1-F^2}$. Put $x_i=\sqrt{\lambda_i}$, $y_i=\sqrt{q_i}$, and $p=2-2t\in(1,2)$. The mean-value theorem gives
\begin{equation}
|x^p-y^p|\le p|x-y|\max(x,y)^{p-1}.
\end{equation}
Cauchy--Schwarz, $\sum_i(x_i-y_i)^2=2(1-F)$, and
$\max(x,y)^{2p-2}\le x^{2p-2}+y^{2p-2}$ prove~\eqref{eq:powercontinuity}. Finite partial sums followed by the summable $2t$-moment majorants justify the countable case. Since $2(1-F)\le2\zeta^2$, the right side is at most
$2\sqrt2\,\zeta\sqrt{Z_\lambda(2t)+Z_q(2t)}$.

Pad the source by the output zeros. Under every exact reindexing of the full tensor target,
\begin{equation}
Z_q(t)=Z_\lambda(t)Z_p(t),\qquad
\zeta\ge\frac{[Z_p(t)-1]Z_\lambda(t)}
{2\sqrt{2Z_\lambda(2t)[1+Z_p(2t)]}}.
\end{equation}
The bound is independent of the reindexing. To see explicitly why it controls all local-unitary overlaps, truncate both complete Schmidt expansions. The change in overlap is bounded by the sum of the two discarded Schmidt-vector norms, which tends to zero. On each finite truncation, the absolute overlap is bounded by
$\sum_{i,j}\sqrt{\lambda_iq_j}\,|u_{ij}v_{ij}|$.
The matrix with entries $|u_{ij}v_{ij}|$ is doubly substochastic: each row and column sum is at most one by Cauchy--Schwarz and the contraction property of the change-of-basis matrices. The finite assignment bound therefore reduces this sum to a partial matching. After zero padding, any finite partial matching extends to a bijection of the complete index sets; all additional contributions are nonnegative. Taking the truncation limit proves the complete-list assignment bound. Thus the reindexing-independent estimate applies to the supremum of local-unitary overlaps, without asserting that an infinite optimizing permutation exists. Jensen gives $Z_\lambda(t)\ge e^{t\mu}$, and~\eqref{eq:mgf} gives $Z_\lambda(2t)^{1/2}\le e^{t\mu+2At^2}$. This proves~\eqref{eq:momenttest}.

For $p=p_{\delta,r}$, $0<\delta\le1/4$, and $\delta e^{2Bt}\le1$, one has $1+Z_p(2t)\le5$ and therefore the conservative certificate
\begin{equation}\label{eq:cert}
\zeta\ge\frac\delta8(e^{Bt}-1)e^{-2At^2},\qquad 0<t\le1/16.
\end{equation}
Set $x=\zeta/\delta$, $z=\log(1+16x)$, and $t=2z/B$. When $t\le1/16$ and $\delta(1+16x)^4\le1$, the right side of~\eqref{eq:cert} is $\zeta(4+32x)e^{-2At^2}$. Thus
\begin{equation}\label{eq:exactinversion}
A\ge\frac{B^2\log(4+32x)}{8\log^2(1+16x)}
\ge\frac{B^2}{4096\log(1+x^2)}.
\end{equation}
For $x\le1$, use $\log(1+16x)\le16x$, $\log(4+32x)>1$, and $\log(1+x^2)\ge x^2/2$. For $x\ge1$, use $\log(1+16x)\le5\log(1+x^2)$ and $\log(4+32x)\ge\log(1+16x)$. The doubled test parameter is important: a smaller naive choice would lose a logarithm at large $x$.

If $\delta B\ge b$ and $x\le\delta^{-1/8}$, both admissibility conditions hold uniformly for sufficiently small $\delta$:
\begin{equation}
\delta(1+16x)^4\le17^4\sqrt\delta\longrightarrow0,
\qquad t=O_b(\delta\log(1/\delta))\longrightarrow0.
\end{equation}
This includes arbitrarily small $x$.

\subsection{A rank-prefix test for the remaining range}
Let $S=-\log\lambda$ have finite mean $\mu$ and let $0<T<B/2$. Suppose a local-unitary overlap with the complete target is at least $\sqrt{1-\zeta^2}$, where $\zeta<\sqrt\delta$. Put
\begin{equation}
v=\max\{\Prb(S<\mu-T),\Prb(S>\mu+T)\},\qquad
N=\#\{i:\lambda_i\ge e^{-\mu-T}\}.
\end{equation}
The count $N$ is finite. The source mass $x_0$ after its largest $N$ entries is at most $v$. Every rare entry associated with $S_i\ge\mu-T$ satisfies
\begin{equation}
(\delta/r)\lambda_i\le(\delta/r)e^{-\mu+T}
<(1-\delta)e^{-\mu-T}.
\end{equation}
There are at least $N$ dominant target entries above the last threshold. Hence the target mass $y_0$ outside its largest $N$ entries is at least $\delta(1-v)$. The strict inequality resolves ties. Applying Cauchy--Schwarz on the prefix and its complement bounds the optimal root overlap by
\begin{equation}
\sqrt{(1-x_0)(1-y_0)}+\sqrt{x_0y_0}.
\end{equation}
This is a finite-prefix mass argument and retains all countable tails. Equivalently it bounds every matching through the rearrangement supremum, without constructing a zero-padded infinite sorted permutation.

If $v\ge\delta/(1+\delta)$, the desired lower bound on $v$ is automatic. Otherwise monotonicity of the two Bernoulli angles gives
\begin{equation}
\sqrt\delta(1-v)-\sqrt{v(1-\delta+\delta v)}\le\zeta.
\end{equation}
The left side decreases from $\sqrt\delta$ to zero. Solving at equality, with the signs checked before squaring, proves
\begin{equation}\label{eq:nu}
v\ge\nu(\delta,\zeta):=
\frac{(\sqrt\delta-\zeta)^2}{1+\delta-2\zeta\sqrt\delta}.
\end{equation}
This proves~\eqref{eq:tailnecessary}. Under~\eqref{eq:mgf}, take $u_* =\log(2/\nu)$ in~\eqref{eq:subgamma}. If $B/2$ exceeded $2\sqrt{Au_*}+8u_*$, the rank-prefix test at a threshold just above this concentration threshold would contradict the two tail upper bounds $\nu/2$. Consequently
\begin{equation}\label{eq:rankconcentration}
B\le4\sqrt{Au_*}+16u_*,\qquad
A\ge\frac{(B-16u_*)_+^2}{16u_*}.
\end{equation}
Here $A$ is the coefficient in~\eqref{eq:mgf}; in terms of the occupation sum $\mathcal A$ it is $32\mathcal A$, explaining the corresponding denominator $512$.

For fixed $\kappa<1$ and $\zeta\le\kappa\sqrt\delta$, $\nu\ge c_\kappa\delta$ and $u_*=L+O_\kappa(1)$. Since $B\ge b/\delta\gg L$,~\eqref{eq:rankconcentration} implies $A\ge c_\kappa B^2/L$. In the remaining range $x\ge\delta^{-1/8}$, one has $L/4\le\log(1+x^2)\le L+O_\kappa(1)$. This joins~\eqref{eq:exactinversion} and proves the uniform spectral lower bound. The split at $\delta^{-1/8}$ is a proof device, not a physical transition.

To transfer the result to energy, choose the interval motion with
$c'=(1+\kappa)/(2\kappa)>1$ and enough room that the split error is at most $c'\ep$. It is then at most $((1+\kappa)/2)\sqrt\delta$. Moreover
\begin{equation}
\log(1+(c'x)^2)\le c'^2\log(1+x^2).
\end{equation}
Appendix~\ref{app:split} gives
\begin{equation}
\log(1+e_A)\ge c_{b,\kappa}\frac{B^2}{g}
-C_{b,\kappa}(1+\log(1/\ep)).
\end{equation}
For $x\le1$, $g\log(1/\ep)\le x^2(L+\log(1/x))\le L+1/(2e)$; for $x\ge1$, it is at most $2(L+1)^2$. With $B\ge b/\delta$ the subtracted term is uniformly negligible. The same proof applies to Bob. Infinite separate energies already satisfy the bound.

\subsection{The maximally entangled target}
For completeness, let $D=\log d$ and $V=\Var(S)$. The reduced-state trace distance is at most the global purified distance $\zeta$. Spectral variation in trace norm and the scalar Lipschitz bound for $x^{1+it}$ give
\begin{equation}\label{eq:charshift}
|1-e^{-itD}|\,|\tr\rho^{1+it}|\le2\sqrt{1+t^2}\,\zeta.
\end{equation}
For the centered characteristic function, $|\E e^{-it(S-\mu)}|\ge1-Vt^2/2$. Choose $t=(V+D^2+1)^{-1/2}$, so $|tD|\le1$ and the characteristic function is at least $1/2$. The elementary bound on $\sin(tD/2)$ then implies
\begin{equation}
V+1\ge cD^2/\zeta^2
\end{equation}
for uniformly small $\zeta$. The collar bound $V\le C[1+\log((1+e_A)/\ep^2)]$ and absorption of $\log(1/\ep)$ prove the lower half of~\eqref{eq:maxent}, uniformly in $d\ge2$.

\section{Finite packets, reference control, and physical energy}\label{app:packets}
\setcounter{equation}{0}
Map the two semicircles to positive and negative half-lines and then use $y=\pm e^x$, including the half-density Jacobian. The vacuum Hardy projection becomes the multiplier~\eqref{eq:hardy}. Its rank is one at each $k$ and $\norm{\mathsf P'(k)}\le\pi/2$. The same-side and cross-side Hardy kernels become multiples of $\operatorname{pv}\sinh((x-x')/2)^{-1}$ and $\cosh((x-x')/2)^{-1}$, respectively; their Fourier transforms yield the displayed $\tanh$ and $\sech$. This fixes the phase convention subsequently used in~\eqref{eq:Pc}.

\subsection{Exact orthogonality and the actual-reference error}
For $\ell=10n$, set
\begin{equation}\label{eq:cosinepackets}
\chi_\ell(x)=\ell^{-1/2}\cos\frac{\pi x}{2\ell}\,\one_{[-\ell,\ell]}(x),\quad
k_j=\frac{2\pi}{\ell}\left(j-\frac{n+1}{2}\right),\quad
\phi_j(x)=\chi_\ell(x)e^{ik_jx}.
\end{equation}
The Fourier frequencies of $\cos^2(\pi x/(2\ell))$ on this interval are only $0,\pm\pi/\ell$, whereas nonzero carrier differences are even multiples of $\pi/\ell$. Hence the packets are exactly orthonormal. They lie in $H^1$, and
\begin{equation}\label{eq:packetvariance}
\int(k-k_j)^2|\widehat\phi_j(k)|^2\,dk
=\norm{\chi_\ell'}_2^2=\frac{\pi^2}{4\ell^2}.
\end{equation}
Let $V$ embed the two copies of these $n$ modes into the full one-particle space. Define $Q=V^*\mathsf PV$ and let $P_c$ be the block sum of $\mathsf P(k_j)$. Because both $\mathsf P$ and $P_c$ are projections,
\begin{equation}\label{eq:nuHS}
\begin{split}
\nu&=\tr[P_c(1-Q)+(1-P_c)Q]
=\norm{\mathsf PV-VP_c}_{\HS}^2\\
&\le2n\left(\frac\pi2\right)^2\frac{\pi^2}{4\ell^2}
=\frac{n\pi^4}{8\ell^2}.
\end{split}
\end{equation}
The $2n$ packet modes generate a full matrix algebra. Its representation on the full fermion Hilbert space has a tensor factorization $\mathcal F_{2n}\otimes\mathcal H_{\rm rest}$, in which the packet algebra acts as $B(\mathcal F_{2n})\otimes 1$. Within the packet factor the relative particle--hole number operator is at least one on the orthogonal complement of the Slater vector $C_n$. Thus $\langle C_n,\rho C_n\rangle\ge1-\nu$. If $w$ denotes this actual overlap weight, projecting the actual full vacuum onto $C_n$ defines a normalized residual vector $\xi_n$ and gives
\begin{equation}
\norm{\Omega-C_n\otimes\xi_n}^2=2(1-\sqrt w)\le2\nu.
\end{equation}
This construction fixes the residual reference from the original vector. It is not an Uhlmann optimization and not a physical projection. For the same even local controls on both vectors, an error $\ep_C$ on $C_n$ therefore gives full-vector return error at most $\ep_C+2\sqrt{2\nu}$ on $\Omega$.

\subsection{Number-preserving controls and energy}
The Slater vector is a product of entangled pairs, with Alice occupations
$p_j=(1+\tanh(\pi k_j))/2$. Its total occupation is concentrated around $n/2$: the $p_j$ are uniformly bounded away from zero and one and satisfy $p_j+p_{n+1-j}=1$. Hoeffding's bound gives exponentially small mass outside $q/n\in[1/4,3/4]$.

Conditioned on $q$, the odds are geometric. Reversing the index order turns them into the decreasing spectrum~\eqref{eq:qsector}, with $h=4\pi^2/\ell=\gamma/n$. Alice's subset is paired with Bob's complement, and phases can be chosen consistently. For each $q$ we perform a local permutation and phase choice in Alice's $q$-particle sector and Bob's $(n-q)$-particle sector, including the neutral output registers. Taking the direct sum preserves each party's field number and hence the $U(1)$ gauge symmetry. Each block acts within a single local parity sector, so the assembled controls are even and commute across the laboratories. Alice's phases can absorb the signs of the paired Slater basis in each charge sector. There is no readout of $q$ and no ancillary copy of it.

In circle coordinates $x=\log\tan(\theta/2)$, the half-density map is $f_j(\theta)=\sqrt{\cosh x}\,\phi_j(x)$. On the compact support,
\begin{equation}\label{eq:rotationderivative}
\norm{D_\theta f_j}_2\le Ce^\ell(\norm{\phi_j'}_2+\norm{\phi_j}_2)\le Ce^\ell
\end{equation}
for the bounded carrier band in~\eqref{eq:cosinepackets}. A bounded spin-frame connection is included in $C$. This is the original rotation generator, not the logarithmic-coordinate translation generator. Compact support gives a positive collar, even though that collar is exponentially small in $\ell$.

For CAR fields, $\norm{[L_0,a(f_j)]}\le C\norm{D_\theta f_j}_2$. A matrix unit in the $n$-mode occupation basis is a product of $O(n)$ bounded creation, annihilation, and number-projector factors. There are at most $4^nd^2$ matrix units after including a $d$-dimensional output. Every unitary coefficient in that basis has modulus at most one. Consequently any such number-preserving unitary satisfies
\begin{equation}\label{eq:matrixunitenergy}
\norm{[L_0,U_X]}\le Cn4^nd^2e^\ell,\qquad
\qform{L_0}{U_X\eta_0}\le\norm{[L_0,U_X]}.
\end{equation}
The commutator is bounded and preserves the operator domain; the vacuum has zero energy. This proves~\eqref{eq:energyupper}. It is a sufficient estimate, not an efficient circuit synthesis.

A principal logarithm may be chosen separately on each finite number block. Its exponential interpolation stays in the same finite gauge-invariant algebra. Every intermediate unitary obeys the same matrix-unit bound, independently of its path parameter. Positive support collars allow direct final-energy additivity for these controls. Sequential paths therefore have logarithmic peak cost $O(n+\log d)$, and unrestricted fixed-laboratory product paths have no larger optimal peak. This establishes the upper objective transfers without using the arbitrary-control domain theorem.

\section{Discrete rank matching and uniform error control}\label{app:counting}
\setcounter{equation}{0}
All constants in this appendix are uniform for $q/n\in[1/4,3/4]$ and the fixed $\gamma=4\pi^2/10$. The analysis remains in the compact-aspect interior regime of rectangular partition asymptotics; it is not an extension of those asymptotics to dilute charge sectors.

\subsection{Counting input and exact tilted moments}
Let
\begin{equation}
D(s)=[z^s]\genfrac{[}{]}{0pt}{}{n}{q}_z,\quad N(y)=\sum_{j\le\lfloor y\rfloor}D(j),\quad
Z(h)=\sum_sD(s)e^{-hs}
=\prod_{j=1}^q\frac{1-e^{-h(n-q+j)}}{1-e^{-hj}},\quad h=\gamma/n.
\end{equation}
Write $\mathsf S$ for the area variable with probability $D(s)e^{-hs}/Z(h)$, to distinguish it from the information variable of Appendix~\ref{app:lower}. The tilted saddle is
\begin{equation}\label{eq:saddle}
s_*=q^2\int_0^1\frac{t\,dt}{e^{c_*+\gamma(q/n)t}-1},\qquad
e^{c_*}=\frac{e^\gamma-1}{e^\gamma-e^{\gamma q/n}}.
\end{equation}
On a fixed interior neighborhood of $s_*$ of width proportional to $n^2$, the rectangular-partition asymptotics and their consecutive-difference estimate~\cite[Corollary~6 and Secs.~5--7]{mpp} give a smooth saddle slope $f$ with
\begin{equation}\label{eq:countslope}
f(s_*)=h,\quad \frac cn\le f(s)\le\frac Cn,\quad
|f(s)-f(t)|\le\frac C{n^3}|s-t|,\quad
\log D(s+1)-\log D(s)=f(s)+O(n^{-2}).
\end{equation}
For clarity, the notation of Ref.~\cite{mpp} translates as follows: its rectangle sides $(m,\ell)$ are $(q,n-q)$ here, and its area index is our $s$ (not our mode count $n$). Its shape variables are therefore $(n-q)/q$ and $s/q^2$. Our charge restriction and the fixed neighborhood of $s_*$ keep these variables in a compact subset of the interior region below the midpoint.

At the discrete tilt whose mean is the selected lattice point, the exact coefficient/probability identity in Ref.~\cite[Eq.~(16)]{mpp} expresses a consecutive coefficient ratio as its exponential tilt factor times a ratio of local probabilities. Lemma~5 gives central probability $\Theta(q^{-2})$; Corollary~6 gives a consecutive difference of order $q^{-4}$ there (the normal approximation's own central difference is smaller). Division yields a relative error $O(q^{-2})=O(n^{-2})$. The smooth saddle parameters supply the slope and its derivative bounds in~\eqref{eq:countslope}. This is the required consecutive-ratio estimate, not differentiation of a leading asymptotic with an uncontrolled remainder.

Summing~\eqref{eq:countslope} backward,
\begin{equation}
\log\frac{D(s-a)}{D(s)}=-af(s)+O(a/n^2+a^2/n^3).
\end{equation}
Terms on the scale $a=O(n)$ are geometrically dominated; their accumulated error is $O(1)$ compared with a geometric sum of order $n$. Earlier terms are exponentially small by unimodality. Thus
\begin{equation}\label{eq:cumulative}
N(s)=\frac{D(s)}{1-e^{-f(s)}}[1+O(n^{-1})],\qquad
\log N(s)-\log N(s-a)=af(s)+O(a/n^2+a^2/n^3+1/n).
\end{equation}
The second formula allows real shifts and floors within the interior neighborhood. To control adjacent cumulative jumps, use the exact identity $N(s-1)=N(s)-D(s)$ in the first formula: each relative jump is $\Theta(1/n)$. One must not subtract two unspecified $O(1/n)$ remainders and claim a smaller error.

The exact product for $Z$ supplies the needed concentration. Its second logarithmic derivative satisfies $\Var_h(\mathsf S)\le q/h^2$. At $h-t$ this bound remains $Cn^3$ for $|t|\le c/n$. Integrating twice gives
\begin{equation}\label{eq:areamgf}
\log\E e^{t(\mathsf S-\E\mathsf S)}\le Cn^3t^2\quad(|t|\le c/n).
\end{equation}
The exact first derivative of $\log Z$, evaluated by a uniform Riemann sum, gives $|\E\mathsf S-s_*|\le Cn$. This calculation differentiates the exact product, not an asymptotic remainder. In particular,
\begin{equation}\label{eq:areatail}
\E(\mathsf S-s_*)^2\le Cn^3,\qquad
\Prb(|\mathsf S-s_*|>w)\le C\exp(-cw^2/n^3)
\quad(Cn\le w\le cn^2).
\end{equation}
The same moment-generating estimate gives a full Bernstein tail beyond that window.

\subsection{Maximally entangled targets, uniformly in dimension}
Let $P_R$ be the decreasing source list of length $M=\binom nq$, padded by zeros to $dM$, and $D_0=\log d$. The target list is exactly
\begin{equation}
Q_R=P_{\lceil R/d\rceil}/d.
\end{equation}
Assume $D_0^2/n\le\kappa_0^2$ for a sufficiently small fixed $\kappa_0$. A rank in the saddle neighborhood is exponentially large in $n$, whereas $d\le e^{\kappa_0\sqrt n}$; ceiling errors in $R/d$ are therefore negligible there. If $s,t$ are the area levels of $R,\lceil R/d\rceil$, the positive cumulative slope first gives $s-t=O(nD_0)$. Equation~\eqref{eq:cumulative} then yields
\begin{equation}
(s-t)f(s)=D_0+O(D_0^2/n),\qquad
\left|\log\frac{Q_R}{P_R}\right|
\le C\left[\frac{D_0|s-s_*|}{n^2}+\frac{D_0^2}{n}\right].
\end{equation}
Take an area window of width $w=\eta_0n^2/D_0$. Choose fixed $\eta_0\le c\log 2$ so the upper restriction in~\eqref{eq:areatail} holds for every $d\ge2$. For sufficiently large $n$, $D_0\le\kappa_0\sqrt n$ gives the lower restriction. Source mass outside it is $O(D_0^2/n)$ by~\eqref{eq:areatail}. Reducing $\kappa_0$ ensures that the rank-division area shift $O(nD_0)$ is at most $w/2$. The target mass outside the same rank interval is therefore also $O(D_0^2/n)$, including all ranks beyond $M$.

On the good interval the log likelihood ratio is bounded. Squaring its bound and averaging with~\eqref{eq:areatail} gives
\begin{equation}
\sum_R(\sqrt{P_R}-\sqrt{Q_R})^2\le C D_0^2/n.
\end{equation}
The complete sorted matching is attained by finite local permutations and phases in the fixed charge sector. The squared phase-aligned vector distance is the displayed sum. Coherent sector assembly adds only exponentially small atypical-charge mass. Appendix~\ref{app:packets} adds $O(n^{-1/2})$ actual-reference error and logarithmic energy $O(n+\log d)$. Taking $n\asymp D_0^2/\ep^2$ proves the upper half of Theorem~\ref{thm:maxent}.

\subsection{Uniform rare-target scaling}
Now assume~\eqref{eq:region}. Put $T=\log(1/\ep)$, $g=\log[1+(\ep/\delta)^2]$, and choose
\begin{equation}\label{eq:parametersD}
n=\lceil KB^2/g\rceil,\qquad v_*=B^2/n,
\qquad w=A_0n^{3/2}\sqrt T,\qquad a_*=B/h.
\end{equation}
First fix $A_0$ so that~\eqref{eq:areatail} at $w/2$ is at most $C\ep^6$; then choose $K$ sufficiently large; only then reduce $\delta_0$. The elementary uniform estimates are
\begin{equation}\label{eq:uniformscales}
g\le(\ep/\delta)^2,\quad n\ge Kb^2/\ep^2,\quad
g/T\le3,\quad gT\le2(L+1)^2,\quad
B/n\le g/(KB)=O_b(\delta L/K),\quad v_*\le g/K.
\end{equation}
In particular $w/n^2\to0$ uniformly, and $a_*/w\le\sqrt3/(\gamma A_0\sqrt K)\le1/4$ after increasing $K$.

At a dominant target threshold $t$, the exact target count and rare-to-dominant count ratio are
\begin{equation}\label{eq:unionD}
K_*(t)=N(t)+rN(t-a_*),\qquad J(t)=\frac{rN(t-a_*)}{N(t)}.
\end{equation}
The target entries lie on the union of the dominant integer grid and its shifted rare grid; the shift $a_*$ need not be integral. For $|t-s_*|\le3w$,~\eqref{eq:cumulative} gives
\begin{equation}\label{eq:Jeta}
\log J(t)=\log\frac\delta{1-\delta}+\eta_t,\qquad
|\eta_t|\le C\left[\frac{B|t-s_*|}{n^2}+\frac{B^2}n+\frac Bn+\frac1n\right].
\end{equation}
The largest terms are bounded by $CA_0\sqrt{gT/K}+Cg/K+o(1)$. Equation~\eqref{eq:uniformscales} makes this at most $L/4$ for the chosen $K$ and small $\delta$. Thus $J(t)\le\sqrt\delta$. This step remains valid when $v_*$ is unbounded.

\subsection{Inverse ranks before cancellation}
For a source rank $R$ at area $s$ with $|s-s_*|\le w$, express its matched target entry as
$Q_R=(1-\delta)Z^{-1}e^{-ht}$ on that union of grids. Dominant-list inclusion implies $t\le s$. The positive cumulative slope in~\eqref{eq:cumulative}, together with $J\le\sqrt\delta$, gives
\begin{equation}\label{eq:locateD}
s-u<t\le s,\qquad u=2+\lceil C_1n\sqrt\delta\rceil\le n.
\end{equation}
This comparison is made before expanding the cancellation. Both source and target relative rank jumps are $O(1/n)$: for the rare part,
$rD(t-a_*)\le CrN(t-a_*)/n\le CK_*(t)/n$, also at ties. Therefore
\begin{equation}
\log N(s)-\log K_*(t)=O(1/n),\qquad
(s-t)f(s)=\log(1+J(t))+O(1/n).
\end{equation}
Writing $\omega_\delta=\delta/(1-\delta)$, the log likelihood ratio is
\begin{equation}\label{eq:likelihoodD}
\ell_R=\log(Q_R/P_R)=\log(1-\delta)
+\frac h{f(s)}\log(1+\omega_\delta e^{\eta_t})+O(1/n).
\end{equation}
Retain the exact identity $\log(1-\delta)+\log(1+\omega_\delta)=0$. Set $X_s=B|s-s_*|/n^2$. The slope estimates,~\eqref{eq:Jeta}, and~\eqref{eq:locateD} now imply
\begin{equation}\label{eq:likelihoodboundD}
|\ell_R|\le C\delta\exp[C(X_s+v_*)](X_s+v_*)+C/n.
\end{equation}
On the good window, $X_s+v_*\le C\sqrt{v_*T}+v_*\le CL/\sqrt K$. Choosing $K$ first makes the right side tend to zero uniformly. A quadratic Hellinger estimate is therefore legitimate there.

The moment-generating estimate~\eqref{eq:areamgf} is applicable at arguments proportional to $B/n^2$, since $B/n\to0$. Its full Bernstein tail also gives $\E X_{\mathsf S}^4\le Cv_*^2$, with the mean displacement $O(n)$ retained. Cauchy--Schwarz then gives
\begin{equation}\label{eq:expaverageD}
\E\left[e^{cX_{\mathsf S}}(X_{\mathsf S}+v_*)^2\right]
\le C(v_*+v_*^2)e^{Cv_*}.
\end{equation}
It follows that the good-rank squared Hellinger contribution is at most
$C\delta^2(v_*+v_*^2)e^{Cv_*}+C/n^2$. Replacing this expression by $C\delta^2v_*$ without a bound on $v_*$ would be invalid.

\subsection{Both target tails and the full error budget}
Choose integer endpoints $s_\pm$ within one of $s_*\pm w$ and define the good rank interval $\mathcal G=(N(s_-),N(s_+)]$. Source mass outside it is $C\ep^6$. For the lower target prefix,~\eqref{eq:unionD} gives
\begin{equation}
Q([1,N(s_-)])\le(1-\delta)\Prb(\mathsf S\le s_-)
+\delta\Prb(\mathsf S\le s_--a_*)\le C\ep^6.
\end{equation}
For the upper tail,~\eqref{eq:locateD} gives, with harmless integer endpoint adjustments,
\begin{equation}
Q((N(s_+),\infty))\le(1-\delta)\Prb(\mathsf S\ge s_+-u)
+\delta\Prb(\mathsf S\ge s_+-u-a_*)\le C\ep^6.
\end{equation}
Here $a_*+u\le w/2$ for the selected parameters. The second bound includes every target rank beyond the finite source length $M$; none is removed or renormalized. Thus
\begin{equation}\label{eq:fullhellD}
2(1-F_{n,q})\le C\delta^2(v_*+v_*^2)e^{Cv_*}+C/n^2+C\ep^6.
\end{equation}
For $v_*\le g/K$ and $K\ge\max(1,2C)$,
\begin{equation}
\frac{(v_*+v_*^2)e^{Cv_*}}{e^g-1}
\le\frac{g/K+g^2/K^2}{2\sinh(g/2)}
\le\frac1K+\frac3{K^2}.
\end{equation}
Use $2\sinh(g/2)\ge g+g^3/24$ for the last term. Since $e^g-1=(\ep/\delta)^2$, $K$ can make the leading error contribution as small a fraction of $\ep^2$ as needed.

Coherent charge-sector assembly, atypical-sector control, and the two actual-reference comparisons give a total phase-aligned vector error bounded by
\begin{equation}\label{eq:totalerrorD}
C\delta\sqrt{(v_*+v_*^2)e^{Cv_*}}+C/n+C\ep^3
+Ce^{-cn/2}+\frac{2C_{\rm packet}}{\sqrt n}.
\end{equation}
The first and last terms are paid by choosing $K$, using~\eqref{eq:uniformscales}; the remaining terms fit by reducing $\delta_0$. This gives error at most $\ep$ for the original full vacuum. Finally
\begin{equation}
\log(1+e_A+e_B)\le Cn+2\log(r+1)+C\log(n+1)
=O_{b,\kappa}(B^2/g),
\end{equation}
because $\log(r+1)\le B+C$ and $n/B\to\infty$ uniformly. This proves the upper half of Theorem~\ref{thm:crossover}, including all four stated objectives.

\section{The exact equal-entropy family}\label{app:entropy}
\setcounter{equation}{0}
For sufficiently large $m$, the function $h_2(\delta)+m\delta\log2$ is strictly increasing near its small solution to~\eqref{eq:entropyroot}. Evaluating at constant multiples of $1/m$ first localizes that solution; then $h_2(\delta_m)=o(1)$ gives $m\delta_m\to1$. Hence
\begin{equation}
B_m=m\log2+\log[(1-\delta_m)/\delta_m]\sim m\log2,
\qquad \delta_mB_m\to\log2.
\end{equation}
The rare target therefore satisfies the broad-tail hypothesis for any fixed $b<\log2$ and all sufficiently large $m$.

For the list~\eqref{eq:nearbell}, its entropy is exactly
\begin{equation}
H(q_m)=h_2(\xi_m)+(1-\xi_m)h_2((1+y_m)/2)+\xi_m\log t_m.
\end{equation}
Consequently the positive bias is determined by
\begin{equation}\label{eq:biasroot}
\log2-h_2((1+y_m)/2)
=\frac{h_2(\xi_m)+\xi_m(\log t_m-\log2)}{1-\xi_m}.
\end{equation}
The right side is positive and of order $m^{-3}$. The left side is strictly increasing in $y_m\in(0,1)$ and equals $y_m^2/2+O(y_m^4)$ near zero. Thus there is a unique small positive root with $y_m^2=\Theta(m^{-3})$. Every probability in both lists is strictly positive.

Let $\ket{q_m}$ denote the phase-aligned state with this list and let $\Phi_2$ be embedded on the first two output basis vectors. Their squared root fidelity is
\begin{equation}
|\langle\Phi_2,q_m\rangle|^2
=\frac{1-\xi_m}{2}(1+\sqrt{1-y_m^2}).
\end{equation}
Therefore $\pd(q_m,\Phi_2)^2=\Theta(\xi_m+y_m^2)=\Theta(m^{-3})$. If $\ep_m\ge a\delta_m$, this perturbation is $o(\ep_m)$ uniformly. A Bell protocol at error $\ep_m/2$ produces $q_m$ within $\ep_m$; conversely a $q_m$ protocol at error $\ep_m$ produces the embedded Bell target within $2\ep_m$ for large $m$. The Bell lower bound allows arbitrary controls on the larger neutral output spaces, and its upper controls extend by the identity on unused basis vectors. The actual energy of this extension is unchanged; one need not reapply the crude $d^2$ matrix-unit bound to an inactive register complement.

Theorem~\ref{thm:maxent} now gives $\Lambda_j(q_m,\ep_m)=\Theta(\ep_m^{-2})$, and Theorem~\ref{thm:crossover} gives $\Lambda_j(p_m,\ep_m)=\Theta(m^2/\log(1+x_m^2))$. Since $m\delta_m\to1$, their ratio is~\eqref{eq:entropyratio}. This proves Corollary~\ref{cor:entropy}. The nonzero Bell perturbation is why this fixed family is not used to claim a comparison at arbitrarily smaller errors.

\section{The binary actual-vacuum construction}\label{app:binary}
\setcounter{equation}{0}
\subsection{Full-reference overlap and Wick minors}
Take the four-mode marginal of the original field vector, with an arbitrary untouched complement. For the controls~\eqref{eq:Tcontrols}--\eqref{eq:Urotation},
\begin{equation}
U_X(t)\ket0=(I-uP_X)\ket0+sT_X\ket1,\qquad u=1-\cos t,\quad s=\sin t.
\end{equation}
Taking the overlap against the same field vector and $\alpha\ket{00}+\beta\ket{11}$ gives~\eqref{eq:signedz} exactly. No marginal purification is changed. Since $P_A,P_B$ commute, $0\le p_{AB}\le\min(p_A,p_B)$, which proves~\eqref{eq:gain}.

In the covariance convention $Q_{ij}=\tr(\rho c_j^\dagger c_i)$, full Wick gives
\begin{equation}\label{eq:wickminors}
p_A=(1-Q_{11})Q_{22}+|Q_{12}|^2,\qquad
p_B=Q_{33}(1-Q_{44})+|Q_{34}|^2,\qquad
c=Q_{31}Q_{24}-Q_{21}Q_{34}.
\end{equation}
Every entry of $Q-P_c$ has absolute value at most $a$. With $v_p=\sqrt{p(1-p)}$,
\begin{equation}
P\le p^2+2pa+2a^2,\qquad
\Rea c\ge p(1-p)-2v_pa-2a^2.
\end{equation}
For $p\le1/8$ and $a\le p/32$ these imply
\begin{equation}
P\le\frac{545}{512}p^2\le\frac{11}{10}p^2,\qquad
\frac{\Rea c}{p}\ge1-p-\frac{\sqrt p}{16}-\frac p{512}\ge\frac{17}{20}.
\end{equation}
For the last inequality, $\sqrt p\le3/8$ gives the lower estimate $3487/4096>17/20$. Using $p=\beta/4$, $\alpha\le1$, and $u^2\le s^2$, we obtain
\begin{equation}
\Rea z-\alpha\ge s^2(\beta\Rea c-2\alpha P)
\ge s^2\left(\frac{17}{20}\beta p-\frac{22}{10}p^2\right)
=\frac3{40}\delta s^2.
\end{equation}
With $s^2=8\eta\le1$,
\begin{equation}
1-|z|^2\le\delta-\frac{3\alpha}{20}\delta s^2
-\left(\frac3{40}\delta s^2\right)^2
\le\delta(1-s^2/8)=(1-\eta)\delta,
\end{equation}
since $\alpha\ge\sqrt3/2$ and $3\sqrt3/40>1/8$. This estimate is uniform as $\eta\downarrow0$, without a comparison-state floor.

The Wick hypothesis cannot be discarded. Let $\rho_C$ be the pure Gaussian state of $P_c$, and let $\ket{i_Ai_B}$ be the rare joint local configuration. The gauge-invariant mixture
\begin{equation}
\rho_{\rm bad}=(1-w)\rho_C+w\ket{i_Ai_B}\bra{i_Ai_B},\qquad w=p/64,
\end{equation}
has covariance within $w\le p/32$ of $P_c$, but is not quasifree. Its rare probability is $(1-w)p^2+w$, whereas its coherent contribution is $(1-w)p(1-p)$. For sufficiently small $p$, with $\delta=16p^2$, the full-swap gain is negative. Thus~\eqref{eq:wickminors}, not covariance proximity alone, supplies the rare-sector scaling. This is a counterexample to a weakened hypothesis, not a counterexample to the physical vacuum construction.

\subsection{A second-order compression estimate using only one derivative}
We need an operator-norm estimate sharper than the first-order Hilbert--Schmidt comparison used for the many-mode reference. Let $T$ embed exactly orthonormal cosine-window packets with carriers on the grid $k_j=k_*+\pi b_j/\ell$, where distinct integer labels differ by at least two. For $H_x=-i\partial_x$, direct Fourier orthogonality gives
\begin{equation}
T^*H_xT=D,\qquad R_1=H_xT-TD,\qquad
T^*R_1=0,\qquad R_1^*R_1=\sigma^2I,\qquad
\sigma^2=\frac{\pi^2}{4\ell^2},
\end{equation}
where $D=\diag(k_j)$. These statements use $H^1$ packets only. Put $B_1=R_1T^*+TR_1^*$. It is bounded, $\norm{B_1}=\sigma$, and $H_0=H_x-B_1$ is self-adjoint on $\Dom H_x$. The packet subspace reduces $H_0$, with $H_0T=TD$. In the compressed Duhamel expansion the first-order term vanishes because $T^*B_1T=0$. A second integral therefore gives
\begin{equation}\label{eq:duhamelF}
\norm{T^*e^{itH_x}T-e^{itD}}\le\tfrac12t^2\sigma^2.
\end{equation}
No second derivative of a packet and no fourth Fourier moment has been assumed.

Use the integral representations
\begin{equation}
\tanh(\pi k)=\frac1\pi\int_0^\infty\frac{\sin(tk)}{\sinh(t/2)}\,dt,
\qquad
\sech(\pi k)=\frac1\pi\int_0^\infty\frac{\cos(tk)}{\cosh(t/2)}\,dt.
\end{equation}
The second moments of the kernels are $28\zeta(3)$ and $\pi^3$, respectively. Applying~\eqref{eq:duhamelF} in the block multiplier~\eqref{eq:hardy} yields
\begin{equation}\label{eq:compressionF}
\norm{Q-P_c}\le\frac{C_0}{\ell^2},\qquad
C_0=\frac{7\pi\zeta(3)}4+\frac{\pi^4}{16}.
\end{equation}
The estimate is independent of the number of packet labels and of their common carrier center. Exact grid orthogonality is part of the statement; it does not automatically cover arbitrary off-grid or numerically whitened packets.

\subsection{Physical modes and ordinary energy}
Set
\begin{equation}\label{eq:exactlengthF}
p=\frac{\sqrt\delta}{4},\qquad
k=\frac1{2\pi}\log\frac{1-p}p,\qquad
\ell_0=\sqrt{128C_0}\,\delta^{-1/4},\qquad
M=\max\left(2,\left\lceil\frac{2k\ell_0}{\pi}\right\rceil\right),\qquad
\ell=\frac{\pi M}{2k}.
\end{equation}
Use the packets $\chi_\ell(x)e^{ikx}$ and $\chi_\ell(x)e^{-ikx}$ in each laboratory. Since $2k\ell=\pi M$ with $M\ge2$, their Gram matrix is exactly the identity. The sampled projection has the occupations and phases in~\eqref{eq:Pc}. Equation~\eqref{eq:compressionF} gives
\begin{equation}
\norm{Q-P_c}\le C_0/\ell^2\le\sqrt\delta/128=p/32.
\end{equation}
The actual marginal is the restriction of the original quasifree fermion vacuum and has full Wick. The local rotations are gauge invariant and therefore act as current observables on the neutral vacuum sector.

For $0<\delta\le1/4$, the chosen parameters satisfy $\ell=O(\delta^{-1/4})$ and $k=O(1+L)$. The circle derivative estimate retains the possibly large carrier. With the spin-frame connection and the CAR norm constant absorbed as in Appendix~\ref{app:packets}, choose
\begin{equation}
\max\{\norm{D_\theta f_j}_2,\norm{[L_0,a(f_j)]}\}\le Ce^\ell(1+k+1/\ell)=:\mathcal D.
\end{equation}
The same bound holds for the creation operator. The product rule gives
\begin{equation}
\norm{[L_0,T_X]}\le2\mathcal D,\qquad
\norm{[L_0,P_X]}\le4\mathcal D,
\end{equation}
and hence $\qform{L_0}{T_X\Omega}\le2\mathcal D$, $\qform{L_0}{P_X\Omega}\le4\mathcal D$. Orthogonality of the output states and $L_0\Omega=0$ give the exact identity~\eqref{eq:rotationenergy}. Thus
\begin{equation}
e_A(t)+e_B(t)\le C\eta e^\ell(1+k+1/\ell)
\le C\eta(1+L)e^{C\delta^{-1/4}}.
\end{equation}
The positive collars and bounded commutators directly give final-energy additivity. Along increasing angles in $[0,\pi/2]$, both $u^2$ and $s^2$ increase. Sequential and simultaneous monotone paths therefore have peak energy equal to the final sum. This proves Theorem~\ref{thm:threshold} without invoking the unrestricted domain result.

\subsection{The elementary lower bound and its scope}
The unit gap gives $L_0\ge1-\ket\Omega\bra\Omega$. If a party's energy is below one, normalize its vacuum output component to obtain a register state $\ket a$ or $\ket b$. The resulting pure-state distance from $\Omega\otimes a$ or $\Omega\otimes b$ is at most $\sqrt{e_A}$ or $\sqrt{e_B}$. Unitarity, opposite locality, and the triangle inequality put the full output within $\sqrt{e_A}+\sqrt{e_B}$ of some $\Omega\otimes a\otimes b$. Every product output is at least $\sqrt\delta$ from the binary target. Consequently
\begin{equation}
\sqrt\delta-\ep\le\sqrt{e_A}+\sqrt{e_B}\le\sqrt{2(e_A+e_B)}.
\end{equation}
If either energy is at least one, the resulting lower bound is automatic. This proves~\eqref{eq:gaplower}. It does not approach the construction's dependence on $\delta$, and it supplies no optimal threshold exponent.

\section{No hidden cancellation of infinite separate energies}\label{app:domains}
\setcounter{equation}{0}
This appendix proves~\eqref{eq:additivity} under the explicit net hypotheses of Section~\ref{sec:model}. Its principal external input is the complementary Connes-cocycle energy theorem of Ceyhan and Faulkner~\cite[Lemma~2, Eq.~(2.33), general-state proof in Sec.~4.2]{ceyhanFaulkner}. The logical order matters: the cocycle bound first recovers one separate form domain, a three-vector lemma recovers the other, and only then is an energy identity differentiated. The argument below applies that theorem to local preparations with pure finite output registers, including controls with a zero vacuum output column. It is independent of the split-spectrum and packet arguments.

\subsection{A positive half-sided translation}
Let $(M,\Omega)$ be standard and $P\ge0$ leave $\Omega$ invariant, with
\begin{equation}\label{eq:hsmiG}
e^{itP}Me^{-itP}\subset M\quad(t\ge0),\qquad
\Delta_M^{is}e^{itP}\Delta_M^{-is}=e^{ie^{-2\pi s}tP}.
\end{equation}
Assume the half-sided modular inclusion is one to which the cited cocycle theorem applies. For a vector $\psi$ of finite $P$-form energy, that theorem gives
\begin{equation}\label{eq:CFenergyG}
\qform P{u'_s\psi}=R_\psi+e^{-2\pi s}(\qform P\psi-R_\psi),
\qquad 0\le R_\psi\le\qform P\psi.
\end{equation}
The complementary cocycle can be a supported partial isometry when the state is not faithful. No finite-relative-entropy assumption from other results in the same paper is imported here.

We also need two properties, which are checked below for the M\"obius net: (i) $\Delta_M^{is}$ converges weakly to $\ket\Omega\bra\Omega$ on the \emph{field} space as $s\to\pm\infty$; (ii) local unitaries in $M'\bar\otimes B(K)$ with bounded $P$ commutator are strongly dense for every finite $K$. Mixing is not inferred from ergodicity alone.

\subsection{Pure-register amplification without changing the physical input}
Let the output dimensions be $a,b$. For a mathematical standard-form calculation only, introduce reference copies $A',B'$ and the faithful vector
\begin{equation}
\widetilde\Omega=\Omega\otimes\Phi_{AA'}\otimes\Phi_{BB'},\qquad
\widetilde M=M\bar\otimes B(K_A)\otimes1_{A'}\otimes1_B\otimes B(K_{B'}).
\end{equation}
Its commutant has $M'$ on the field and full matrices on $A',B$. The modular operator is $\Delta_M$ on the field and the identity on finite factors; the positive generator is $P\otimes1$. The \emph{actual} vector is instead
$\widetilde\eta_0=\Omega\otimes\ket{0_A}\otimes\ket{0_{A'}}\otimes\ket{0_B}\otimes\ket{0_{B'}}$, and the actual prepared vector is $UV\widetilde\eta_0$. Controls act trivially on the two reference copies.

Let $p'$ be the complementary support of $\widetilde\eta_0$, namely the identity on the field and the zero-state projections on $A',B$. Put $D=ab$ and let $\sigma'_s$ be the complementary modular action, trivial on matrix entries. The supported cocycle transformation law gives
\begin{equation}\label{eq:cocycleG}
u'_s=D^{-is}\sigma'_s(V)p'V^*,\qquad
u'_s UV\widetilde\eta_0=D^{-is}U\sigma'_s(V)\widetilde\eta_0.
\end{equation}
The first identity follows from the finite density ratio between $I/D$ and the rank-one support projection, tensored with identical field weights, and the inner-perturbation rule. At $s=0$ it is a support projection, not an everywhere unitary. The second identity has norm one, retains the pure spectator copies, and is exactly the physical vector up to a scalar phase. The matrix factors carry trivial flows, so the amplified pair inherits the half-sided relations. With finite final $P$-form energy, the general-vector cocycle theorem applies on the support in~\eqref{eq:cocycleG}. Removing the phase gives
\begin{equation}\label{eq:physicalflowG}
\qform P{U\sigma'_s(V)\eta_0}\le\qform P{UV\eta_0}\qquad(s\ge0).
\end{equation}
The entangled standard reference is never supplied to the physical protocol.

\subsection{Recovering the individual form domains}
Write $V$ as a matrix over $M'$ and let
\begin{equation}
b_V=\sum_j\langle\Omega,V_{j0}\Omega\rangle\ket j.
\end{equation}
Mixing and density of $M\Omega$ give $\sigma'_s(V)$ converging weakly, entrywise, to its vacuum expectation matrix. Consequently
\begin{equation}
U\sigma'_s(V)\eta_0\ \rightharpoonup\ U(\Omega\otimes\ket{0_A})\otimes b_V.
\end{equation}
Closed nonnegative forms are weakly lower semicontinuous: express the form as the supremum of squared norms after bounded spectral cutoffs. If $b_V\ne0$,~\eqref{eq:physicalflowG} therefore implies
\begin{equation}\label{eq:nonzerocolumnG}
\norm{b_V}^2\qform P{U\eta_0}\le\qform P{UV\eta_0}<\infty.
\end{equation}
The complete column is needed; its $(0,0)$ entry alone may vanish even for a register-only bit flip.

If $b_V=0$, choose one fixed regular unitary $W\in M'\bar\otimes B(K_B)$ approximating $V^*$ strongly enough on $V(\Omega\otimes\ket{0_B})$ that
\begin{equation}
\norm{WV(\Omega\otimes\ket{0_B})-\Omega\otimes\ket{0_B}}<\tfrac12.
\end{equation}
Then $\norm{b_{WV}}>1/2$. A bounded commutator preserves the form domain and gives
\begin{equation}
|\qform P{W\psi}-\qform P\psi|\le\norm{[P,W]}\norm\psi^2.
\end{equation}
The estimate follows on $\Dom P$ from unitarity and the bounded commutator. Use the spectral-cutoff core $\Dom P$ for the closed form: the upper bound applied to differences makes $W$ continuous in the form norm on this core. Closedness extends the upper bound to $\Dom P^{1/2}$. Applying it to $W^*$ gives the reverse bound there. Since $W$ commutes with $U$, the vector $U(WV)\eta_0$ has finite energy. Apply~\eqref{eq:nonzerocolumnG} to this modified pair to obtain $U\eta_0\in\Dom P^{1/2}$. The witness is only a domain argument; no uniform bound along an approximation sequence is asserted, and $W$ is not added to the physical protocol.

\subsection{The any-two-finite lemma}
For the original pair, assume $[U,V]=[\alpha_t(U),V]=0$ for sufficiently small $t\ge0$, where $\alpha_t=\operatorname{Ad}e^{itP}$. Set
\begin{equation}
F_X(t)=\langle X\eta_0,e^{itP}X\eta_0\rangle,\quad
a_t=U^*\alpha_t(U),\quad b_t=V^*\alpha_t(V).
\end{equation}
Vacuum invariance gives
\begin{equation}\label{eq:crossG}
F_{UV}-F_U-F_V+1
=\langle\eta_0,(a_t-1)(b_t-1)\eta_0\rangle.
\end{equation}
The three lengths $\norm{(a_t-1)\eta_0}$, $\norm{(b_t-1)\eta_0}$, and $\norm{(a_tb_t-1)\eta_0}$ satisfy triangle inequalities. Their squares are $2(1-\Rea F_U)$, $2(1-\Rea F_V)$, and $2(1-\Rea F_{UV})$. For every unit vector $\psi$, spectral calculus gives the extended identity
\begin{equation}\label{eq:formintegralG}
\qform P\psi=\frac1\pi\int_\R\frac{1-\Rea\langle\psi,e^{itP}\psi\rangle}{t^2}\,dt.
\end{equation}
The integrands are even and integrable away from zero. The triangle bounds therefore show that finiteness of any two of the three energies implies finiteness of the third. Only after this domain step use
$F_X(t)=1+it\qform P{X\eta_0}+o(t)$ and $1-\Rea F_X(t)=o(|t|)$. Cauchy--Schwarz bounds the right side of~\eqref{eq:crossG} by
$2\sqrt{(1-\Rea F_U)(1-\Rea F_V)}=o(t)$. Its imaginary linear coefficient gives
\begin{equation}\label{eq:PaddG}
\qform P{UV\eta_0}=\qform P{U\eta_0}+\qform P{V\eta_0}.
\end{equation}
In the preceding subsection, final energy and $U$'s energy were made finite, so this lemma recovers $V$'s domain for the \emph{original} pair. No infinity was subtracted.

\subsection{Verification for the M\"obius vacuum net}
Let $G=(L_1+L_{-1})/2$ and $P_\pm=L_0\pm G$. These are positive parabolic generators. In the coordinate $y=\tan(\theta/2)$ their positive flows are $y\mapsto y+t$ and $y\mapsto y/(1-ty)$, contracting Alice's and Bob's half-lines respectively. Haag duality identifies opposite interval algebras with commutants, and geometric modular action supplies~\eqref{eq:hsmiG}, with opposite orientations for the two applications. The closed form sum is
\begin{equation}\label{eq:formsumG}
\qform{P_+}{\psi}+\qform{P_-}{\psi}=2\qform{L_0}{\psi},\qquad
\Dom L_0^{1/2}=\Dom P_+^{1/2}\cap\Dom P_-^{1/2}.
\end{equation}
This follows on the common finite-energy M\"obius core and then by essential self-adjointness and closure of the nonnegative form sum.

For mixing, the geometric modular group is a noncompact hyperbolic M\"obius subgroup. Moore's spectral theorem, in the formulation recalled by Morinelli and Neeb~\cite[Sec.~5.1, Theorem~5.1(b)]{morinelliNeeb}, gives absolutely continuous spectrum off the invariant subspace. The Lie algebra is simple, the hyperbolic element is non-elliptic, and the unique invariant field vector is $\Omega$. Polarization and the Riemann--Lebesgue lemma therefore give the required weak limit in both directions. After finite amplification the limit is $\ket\Omega\bra\Omega\otimes I$ on the register and reference factors, not a projection onto the entangled standard reference.

For regular-unitary density, take a bounded self-adjoint logarithm of a local unitary. Inner continuity and Kaplansky density approximate it strongly by uniformly bounded self-adjoint operators in smaller intervals. Average each over a smooth compactly supported M\"obius neighborhood whose transformed smaller interval remains inside the original interval. Translation of the averaging kernel makes the orbit norm differentiable, hence gives bounded commutators with the relevant Lie generators. Shrinking the averaging neighborhood preserves strong convergence. Duhamel's formula for $W=e^{iA}$ bounds $\norm{[P_\pm,W]}$ by $\norm{[P_\pm,A]}$ for each averaged logarithm $A$, and the bounded commutator preserves the generator domain. Exponentiation gives the required strongly dense regular unitaries. Their derivative bounds may diverge; the domain proof needs only one witness.

If the final $L_0$ energy is finite,~\eqref{eq:formsumG} makes both final parabolic energies finite. Apply the one-generator argument with Alice first for $P_+$ and Bob first for $P_-$. Both separate vectors then lie in both parabolic form domains. Summing~\eqref{eq:PaddG} proves~\eqref{eq:additivity}. Conversely, if both separate energies are finite, the any-two lemma gives finite final energy and equality. If a separate energy is infinite, the implication just proved forbids finite final energy, so both sides of~\eqref{eq:additivity} are infinite. This completes the extended-valued statement under the stipulated hypotheses. It makes no claim for arbitrary commuting controls in an unrelated Hamiltonian system.

\section{Verification scope and reproducibility}\label{app:verification}
\setcounter{equation}{0}
The supplied Lean 4 and mathlib evidence is explicitly partial. It comprises 26 mathematical modules and five declaration-free audit modules, containing 327 named theorem or lemma declarations. Its complete-list spectral results cover finite and countable normalized lists, centered log-square assumptions, and transfer through specified complete Schmidt expansions. They do not establish the actual split-density estimates or the real-moment crossover theorem.

A connected finite statement treats the \emph{same} actual covariance $Q$ and rank-$n$ comparison projection $P_c$ in $2n$ modes, with $0\le a<1/2$ and $\norm{Q-P_c}\le a$. Under the supplied full Wick, projection-symmetry, original-reference, and common-control hypotheses, the accepted endpoint proves
\begin{equation}\label{eq:leanendpoint}
\begin{aligned}
\ep_{\rm orig}&\ge\sqrt w\,(\ep_C-2\eta_C)_+
\ge(1-a)^n(\ep_C-2\eta_C)_+,\\
\eta_C&=\min\!\left(1,\frac{\sqrt n\,a}{1-a}\right),\qquad
w\ge(1-a)^{2n}.
\end{aligned}
\end{equation}
Here $\ep_{\rm orig}$ and $\ep_C$ denote errors, not energies; $\ep_C$ remains the comparator error of those actual controls. No concrete rank-lattice lower bound is silently supplied for it. Full Wick includes vanishing charged words and all balanced determinant moments, including repeated indices and the empty word. Covariance and gauge invariance alone are not substituted for these hypotheses. The main declaration is \texttt{original\_full\_wick\_common\_controls\_bound} in the namespace \texttt{C125OriginalReferenceBound}.

The historical cold run reports 31 zero-exit compiles with zero reuse of case dependencies. The saved reconciliation counts 733 standard-only axiom prints, comprising 727 canonical requests and six generated helper checks. The original verifier's overall status was nevertheless \texttt{FAIL}, because its inline-print policy did not recognize external importing audit wrappers. A separate saved reconciliation accepted the compiler and axiom evidence as \emph{explicitly partial}. Both saved records bind the historical environment. A portable project or venue build requires its own pinned dependencies and validation receipt.

The canonical split/current lift, continuum Wick realization, Hardy compression, discrete counting estimates, physical energy commutators, and unrestricted domain theorem remain analytic. In particular, neither Theorem~\ref{thm:crossover} nor Theorem~\ref{thm:threshold} is a Lean-verified physical theorem. The supporting verification note maps the actual sources, hypotheses, declarations, hashes, and historical receipts.

The saved preparation and AI review replays each passed 11,000 assertions across six programs. The crossover checks cover finite-list moments, exact-integer matching and high-precision parameter tests. The binary checks use finite Fock matrices and non-interval-certified Hardy quadrature. Commands and outputs accompany the article.

The supplied binary scalar checks and the spectrum illustration show finite examples of the stated constructions. The plotted roots are numerical and the examples give no calibrated energy constants.

For the fixed-$r$ benchmark, see result (1) of the DRE8 report and the preceding DRE7 note \emph{Separate packet width from mode count}, both included under \path{sources/retained_analytic/}.

\subsection{Research method and contributions}\label{sec:contributions}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and controls, and supervised research, criticism, repair, formalization, and manuscript preparation. AI models contributed substantively to hypothesis generation, derivations, proof drafts, code, literature comparisons, criticism, and writing. The research underwent repeated internal review, including blinded critics and scoped Lean passes, followed by the documented AI scientific and editorial review supplied with this version. These processes are not external human peer review. The analytic arguments outside the stated formal scope have not been independently validated by an external mathematical referee.

The scientific claims are retained from the C125 / DOTG16a lineage through DRE13. The revision changes organization, exposition, figures, and reference locations, without strengthening the physical theorems. Its change log and source map distinguish established claims, expanded explanations, literature context, and fresh finite checks.

\subsection{Acknowledgments and availability}
The author acknowledges the foundational and technical contributions cited at their points of use, especially the authors of the operator-algebraic and fermionic embezzlement theories, the canonical split-density analysis, the partition asymptotics, and the modular-energy input. The author also acknowledges the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. EQP AI supported the research program.

The private package includes editable sources, lineage, formal and numerical records, and indexed literature. Public archiving and portable Lean validation remain pending.

\clearpage
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}